\documentclass[a4paper,11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage[margin=23mm,top=22mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,needspace}
\usepackage{float,algorithm}
\usepackage[indLines=true,noEnd=true]{algpseudocodex}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,69,105}
\usepackage[colorlinks,allcolors=inkblue,bookmarksnumbered]{hyperref}
\newcommand{\paperauthor}{Vladimir Kolmogorov}
\hypersetup{pdfauthor={\paperauthor},pdftitle={A Goemans\textendash Williamson approximation for MAX-CUT in \~O(m/\unichar{949}) time}}
\newtheorem*{maintheorem}{Main theorem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\F}[1]{\left\|#1\right\|_{\mathrm F}}
\newcommand{\op}[1]{\left\|#1\right\|_{\rm op}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\cut}{\operatorname{cut}}
\newcommand{\GW}{\beta_{\rm GW}}
\newcommand{\SDP}{\mathrm{SDP}}
\newcommand{\PER}{\mathrm{SDP}_{\triangle}}
\newcommand{\MC}{\mathrm{OPT}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cL}{\mathcal L}
\newcommand{\tO}{\widetilde O}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\setlist[itemize]{leftmargin=1.6em,itemsep=.25ex,topsep=.6ex}
\allowdisplaybreaks[1]

\begin{document}

\begin{center}
  {\LARGE\bfseries A Goemans--Williamson approximation\\[3pt]
   for MAX-CUT in \(\tO(m/\eps)\) time\par}
  \medskip
  {\large\paperauthor\par}
  Institute of Science and Technology Austria\\
  \href{mailto:vnk@ist.ac.at}{\texttt{vnk@ist.ac.at}}
\end{center}

\begin{abstract}
We give a randomized $(\GW-\eps)$-approximation algorithm for MAX-CUT on graphs with $m$ edges of nonnegative weight, where $\GW\simeq 0.878567$ is the Goemans--Williamson constant.
For constant success probability the algorithm uses $O((m/\eps)\log^3(2m))$ operations on logarithmic-size words, including the cost of the random bits.
This improves on the $\tO(m/\eps^{7/2})$ running time of Lee and Padmanabhan (COLT 2020), the best previously known bound with nearly linear dependence on $m$.
In fact, the algorithm returns an upper bound $B$ on the value of the Goemans-Williamson semidefinite relaxation strengthened by all \emph{perimeter inequalities}, together with a cut of weight at least $(\GW-\eps)B$.
\end{abstract}

\begingroup
\fontsize{8.5}{9.8}\selectfont
\leftskip=10mm \rightskip=10mm
\noindent\textbf{AI declaration.} The author asked OpenAI's Codex to improve the dependence on $\eps$ for MAX-CUT while keeping the running time nearly linear in $m$.
On 30~November, 2026, Codex obtained complexity $\tO(m/\eps^{3/2})$, and on 16 December
improved it to $\tO(m/\eps)$.
Codex analyzed both algorithms and drafted this paper, including the theorem statements and proofs.
The author has a partial understanding of the structure of the algorithm.
Through repeated interactions with Codex, the author used this understanding to shape the current presentation, which differs substantially from the original.
The author has not yet independently verified the proofs.
\par
\endgroup

\section{Introduction}\label{sec_intro}

% Keep the main theorem on the first page.
\begingroup
\abovedisplayskip=7pt plus 2pt minus 4.5pt
\belowdisplayskip=\abovedisplayskip

Let $G=(V,E,c)$ be an undirected graph with $n$ vertices, $m\ge1$ edges and nonnegative edge weights.
For $S\subseteq V$ let $\cut(S)$ be the sum of the weights of edges with exactly one endpoint in $S$.
Write $\MC=\max_S\cut(S)$.
Consider the optimization problem
\begin{equation}\label{eq_gw}
 \max_{\substack{u_i\in\R^d,\ \|u_i\|_2=1\\i\in V}}
 \ \sum_{ij\in E} c_{ij}\frac{1-\ip{u_i}{u_j}}2 .
\end{equation}
For $d=1$ the vectors are signs and the maximum is $\MC$.
For $d=n$ the Gram matrices $(\ip{u_i}{u_j})_{i,j\in V}$ are precisely the positive semidefinite matrices with diagonal $\one$.
This gives the Goemans-Williamson semidefinite program (SDP)~\cite{gw}, whose value we denote by $\SDP$.
A uniformly random hyperplane through the origin separates two unit vectors at angle $\alpha$ with probability $\alpha/\pi$.
Thus the expected weight of the cut is at least the value of the vectors in~\eqref{eq_gw} times
\begin{equation}\label{eq_ratio}
 \GW=\min_{0<\alpha\le\pi}\frac{2\alpha}{\pi(1-\cos\alpha)} .
\end{equation}

Write $\PER$ for the value of~\eqref{eq_gw} with $d=n$ and the additional constraints
\begin{equation}\label{eq_per}
 H_{ijl}(u):=1+\ip{u_i}{u_j}+\ip{u_i}{u_l}+\ip{u_j}{u_l}\ge 0
 \qquad(i,j,l\ \text{distinct}).
\end{equation}
For signs $H_{ijl}(u)$ is zero or four, so $\MC\le\PER\le\SDP$.
With $x_{ij}=(1-\ip{u_i}{u_j})/2$, inequality~\eqref{eq_per} becomes $x_{ij}+x_{il}+x_{jl}\le 2$.
Deza et al.~\cite[p.~126, (2)]{deza} call this a \emph{perimeter inequality}.
SDPs for bounded-degree MAX-CUT~\cite{fkl,hk,buhai} impose both~\eqref{eq_per} and the triangle inequalities $x_{ij}\le x_{il}+x_{jl}$.
Given $d$-dimensional unit vectors satisfying both families, Chang et al.~\cite[Theorem~1.1]{cgl} obtain a cut of expected weight at least $(\GW+2^{-O(d)})$ times the value of the vectors in~\eqref{eq_gw}.

\begin{maintheorem}\phantomsection\label{thm_cut}
Given $G$ and $0<\eps,\delta<1$, a randomized algorithm returns a cut $S$ and a number $B$ such that, with probability at least $1-\delta$,
\begin{equation}\label{eq_cut}
 B\ge\PER,\qquad \cut(S)\ge(\GW-\eps) B .
\end{equation}
On every run the algorithm uses
\begin{equation}\label{eq_work}
 O\!\left(\frac{m}{\eps}\log^3(2m)\log(2/\delta)\right)
\end{equation}
word operations, counting each independent fair random bit as one operation.
\end{maintheorem}
\endgroup

We use an edge list and a word RAM with $O(\log(2m/(\eps\delta)))$ bits per word.
Vertex names and the numerators and denominators of the input weights fit in a word.
The accuracy and failure parameters may be specified by dyadic lower bounds within a factor two.
We count word additions, multiplications, integer divisions, comparisons, bit operations and memory accesses.
We specify a cut by listing one side.
For fixed $\eps$, Corollary~\ref{cor_fixed} gives the sharper bound $O_\eps(m\log^2(2m)\log(2/\delta))$.

\paragraph{Related work.}
Table~\ref{tab_complexity} compares our algorithm with solvers for the Goemans-Williamson SDP.
The \hyperref[thm_cut]{main theorem} guarantees a cut relative to $\PER$, without requiring vectors of value close to $\SDP$.
Here $\tO$ hides powers of $\log(2nm/\eps)$, and $n\times n$ matrix multiplication takes $O(n^\omega)$ operations.

\begin{table}[H]
\centering\small
\caption{MAX-CUT running times in arithmetic operations for relative SDP error $\eps$ (regular graphs and fixed $\eps$ for Arora-Kale). The last row counts word operations for~\eqref{eq_cut} with $\delta=1/3$.}
\label{tab_complexity}
\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Paper & Running time & Output\\
\midrule
Helmberg et al.~\cite{hrvw} & $\tO(m+n^{\omega+1/2})$ & Dense SDP matrix\\
Klein-Lu~\cite[Lemma~4]{kl} & $\tO(mn/\eps^3)$ & Sum of rank-one matrices\\
Iyengar-Phillips-Stein~\cite[preprint, Cor.~1]{ips} & $\tO(mn^2/\eps)$ & Feasible SDP solution\\
Pham-Griggs-Saunderson~\cite{pgs} & $\tO(mn/\eps^{3/2})$ & Gaussian sample\\
\midrule
Arora-Kale~\cite[Theorem~2]{ak} & $\tO_\eps(m)$ & Implicit SDP solution\\
Steurer~\cite[Theorem~1.1]{steurer} & $\tO(m\,\operatorname{poly}(1/\eps))$ & SDP solution on retained edges\\
Lee-Padmanabhan~\cite[Theorem~3]{lee-padmanabhan} & $\tO(m/\eps^{7/2})$ & Implicit SDP solution and cut\\
\midrule
\textbf{This paper} & $O((m/\eps)\log^3(2m))$ & Cut $S$ and upper bound $B$\\
\bottomrule
\end{tabular*}
\end{table}

Let $W$ be the total weight of edges with distinct endpoints and $\mathcal L_G$ the graph Laplacian.
For the Gram matrix $X$ in~\eqref{eq_gw}, the objective is $\Tr(\mathcal L_G X)/4$ and $\sum_{i,j}|(\mathcal L_G/4)_{ij}|=W$.
A random cut gives $\SDP\ge W/2$, so additive error $\eps W/2$ suffices.
We allow $X_{ii}\le 1$ since raising the diagonal to one preserves positive semidefiniteness and cannot lower the objective.

The dual log barrier of Helmberg et al.\ takes $\tO(\sqrt n)$ Newton steps of cost $O(n^\omega)$ each~\cite[Appendix~A.1.1]{pad}.
For Pham et al.~\cite[Theorems~4.10, 5.1 and Remark~4.12]{pgs}, diagonal dominance of $\mathcal L_G$ gives $\rho\le 2$, hence $O(n/\eps)$ eigenvector computations with $\tO(\eps^{-1/2})$ sparse matrix-vector products each.
Their Gaussian sample has the approximate SDP solution as covariance.

Steurer's SDP~\cite[Section~2.3]{steurer} specializes to~\eqref{eq_gw} for MAX-CUT.
His label vectors give $u_i=v_{i,+}-v_{i,-}$.
Conversely, take $v_{i,\pm}=(v_0\pm u_i)/2$ for a unit vector $v_0$ orthogonal to all $u_i$.
Omitting isolated vertices and splitting each edge into three copies ensures $m>n$ as required.
For $W>0$, Steurer~\cite[Section~3.4]{steurer} retains edges of total weight at least $(1-\eta)W$ with normalized SDP value at least $\SDP/W-\eta$.
Extending by arbitrary unit vectors gives value at least $(1-\eta)(\SDP-\eta W)$, so $\eta=\eps/3$ suffices.
We adapt his reweighting to reduce the cost of solving linear systems.

Lee and Padmanabhan~\cite[Theorem~13]{lee-padmanabhan} obtain $\tO(m/\eps^5)$ time for the Arora-Kale method on general graphs with expected relative SDP error $\eps$.
Chebyshev approximation~\cite{azl} reduces the cost per projection to $\tO(m/\sqrt\eps)$, giving $\tO(m/\eps^{9/2})$ time~\cite[p.~2]{lee-padmanabhan}.
Lee and Padmanabhan~\cite[Table~2]{lee-padmanabhan} reduce the number of projections from $\tO(\eps^{-4})$ to $\tO(\eps^{-3})$.
Their bound includes a $(1-\eps)\GW$-approximation for MAX-CUT~\cite[p.~7]{lee-padmanabhan}.

Lindsey~\cite[Sections~2.1, 3.1 and 5.1]{lindsey-entropy} studied the entropy-regularized dual numerically for MAX-CUT.
Cai and Lindsey~\cite{cai-lindsey-dual} analyzed a related dual gradient method.
At each step we use one random sign vector to estimate the dual gradient and form one coordinate of each primal vector.
We combine rational approximation~\cite{ssv,osv} with variance reduction for linear systems~\cite{svrg,garber}.

Hsieh and Kothari~\cite[Algorithm~2]{hk} analyze the rounding algorithm of Feige et al.~\cite{fkl} for bounded-degree graphs.
Cohen-Addad et al.~\cite[Section~3.2]{caglp} extend this analysis to weighted graphs where a few neighbors carry much of the incident weight.
We combine~\eqref{eq_per} with the Gaussian shifts of Buhai et al.~\cite[Section~3]{buhai}.
Our bound uses the coincidence probability~\eqref{eq_s} and allows some perimeter inequalities to fail.
We compare the guarantees after Theorem~\ref{thm_mwu}.

\section{Reducing MAX-CUT to signed SDPs}\label{sec_dual}

The main result follows from two theorems stated in Section~\ref{sec_reduction}.
Theorem~\ref{thm_signed} gives an algorithm for a single signed SDP.
Theorem~\ref{thm_reduction} shows how to find a cut using this algorithm as a subroutine.

We call a graph \emph{normalized} if it has no loops or isolated vertices and its weights are positive integers of $O(\log(2m))$ bits divided by their sum.
Thus the total weight is one.
Appendix~\ref{sec_cut_proof} reduces the input to a normalized graph with parallel edges combined.
We keep $m$ as an upper bound on the number of input edges.

We write $a\lesssim b$ if $a\le C b$ for an absolute constant $C$, and $a\asymp b$ if both inequalities hold.
We use $\log$ for the natural logarithm.
Powers of two include $2^j$ with negative integer $j$ unless an integer is required.
We write $\one$ for the all-ones vector and $\one_{\mathcal E}$ for the indicator of an event $\mathcal E$.

Fix a power of two $L\asymp\log(2m)$ with a sufficiently large constant factor.
For each signed problem we specify a final accuracy $1/K_f$, where $K_f\ge1$ is a power of two bounded by a fixed polynomial in $m$.
The solver uses scales $\theta=KL$ with $K$ ranging over powers of two from one to a constant multiple of $K_f$.
Write $\ell_K=1+\log_2 K$.
We take $L$ large enough that $\ell_K\le L$ at every scale, $2(1+\log n)\le L$ and the size bounds in Appendix~\ref{sec_finite} hold.

\subsection{The signed SDP}\label{sec_signed}

For a normalized graph define
\begin{equation}\label{eq_s}
 \pi_i=\frac12\sum_{e\ni i}c_e,\qquad
 P_{ij}=\frac{1}{2\pi_i}\sum_{e=ij}c_e,\qquad
 s=\sum_i\pi_i\sum_j P_{ij}^2 .
\end{equation}
Choose an edge according to its weight and then a uniformly random endpoint $i$.
The probability of choosing $i$ is $\pi_i$ and the conditional probability that the other endpoint is $j$ is $P_{ij}$.
The \emph{coincidence probability} $s$ is the probability that two independent draws from row $i$ of $P$ agree when $i$ is drawn from $\pi$.
For an unweighted $d$-regular graph, $s=1/d$.
For a star with positive edge weights, $s\ge1/2$ since the chosen endpoint is a leaf with probability at least $1/2$.

\Needspace{9\baselineskip}
Each call to the solver uses a normalized graph with $m'=O(m)$ edges.
Each edge $e$ has a sign $\sigma_e\in\{-1,1\}$.
We allow parallel edges of either sign and sum their weights in~\eqref{eq_s} regardless of sign.
We use $\pi$ and $P$ for the current graph, $s'$ for its coincidence probability and $s$ for the coincidence probability of the original normalized graph.
Fix $\kappa=2^{-30}$ and define
\begin{equation}\label{eq_signed}
 J(v)=\sum_{e=ij\in E}c_e\frac{1+\sigma_e\ip{v_i}{v_j}}2
            +\kappa\sum_i \pi_i(1-\|v_i\|_2^2),\qquad
 J^*=\max_{\|v_i\|_2\le1}J(v).
\end{equation}
We approximately maximize $J$ for one fixed signed graph at a time.
The vectors may have any common dimension, so~\eqref{eq_signed} is an SDP in their Gram matrix.
The term with coefficient $\kappa$ gives a positive lower bound on the diagonal entries of the linear systems in Appendix~\ref{sec_products}.
Lemma~\ref{lem_deficit} accounts for this term in rounding.

On the original graph all signs are negative, so $J$ agrees with~\eqref{eq_gw} on unit vectors and $\PER\le\SDP\le J^*$.
When we use several signed graphs, we add three positive edges for each sampled triple $(i,j,l)$.
On unit vectors, after undoing the normalization and subtracting a constant, these edges add a positive multiple of $H_{ijl}$ to~\eqref{eq_gw} (Appendix~\ref{sec_game}).
Since $H_{ijl}\ge0$ on every feasible solution of the perimeter SDP, each adjusted upper bound is at least $\PER$.

The vectors we round may violate~\eqref{eq_per}.
We obtain the cut guarantee~\eqref{eq_cut} without constructing a near-optimal solution of the perimeter SDP, either explicitly or implicitly.

\Needspace{19\baselineskip}
\subsection{The solver and the reduction}\label{sec_reduction}

\begin{theorem}[Solving the signed SDP]\label{thm_signed}
There is a randomized algorithm for~\eqref{eq_signed} that takes a normalized signed graph as in Section~\ref{sec_signed} and a power of two $K_f\ge1$ bounded by a fixed polynomial in $m$.
It returns dyadic vectors $v_i$ of norm at most one in dimension $O(K_f L/\ell_{K_f})$ and a rational number $B'\in[0,1+\kappa]$.
All output numerators and denominators have $O(L)$ bits.
The outputs satisfy
\begin{equation}\label{eq_signed_out}
 \Pr(B'<J^*)\le 2^{-L/8},\qquad
 \E\big[(B'-J(v))_+\big]\le \frac{1}{K_f} .
\end{equation}
Here $a_+=\max\{a,0\}$.
The number of word operations on every run is
\begin{equation}\label{eq_signed_work}
 O\!\left(m K_f L^3\,\frac{1+\sqrt{K_f s'}}{\ell_{K_f}}\right).
\end{equation}
\end{theorem}

The reduction uses fresh random bits in each call, so~\eqref{eq_signed_out} holds conditionally on the current signed graph and all preceding outcomes.
In the multiplicative weights algorithm we take the minimum of the adjusted upper bounds, so each bound must be reliable.
For the vectors we use the average error over the calls, so a bound in expectation suffices.

\begin{theorem}[Reduction from MAX-CUT]\label{thm_reduction}
Let $G,\eps,\delta$ be as in the \hyperref[thm_cut]{main theorem}.
Given any solver with the output guarantees of Theorem~\ref{thm_signed}, there is a randomized algorithm that returns a cut $S$ and a number $B$ such that, with probability at least $1-\delta$, $B\ge\PER$ and $\cut(S)\ge(\GW-\eps)B$.
It makes $Q$ adaptive calls to the solver on normalized signed graphs with $O(m)$ edges, all with the same $K_f=O(1/\eps)$.
If $s'_j$ is the coincidence probability of the graph in call $j$, then on every run
\begin{equation}\label{eq_calls}
 Q=O\!\left(\log(2/\eps)\log(2/\delta)\right),\qquad
 \sum_{j=1}^Q\frac{K_f(1+\sqrt{K_f s'_j})}{\ell_{K_f}}
 =O\!\left(\frac{\log(2/\delta)}{\eps}\right).
\end{equation}
The work outside the calls is $O((m/\eps)L^3\log(2/\delta))$ word operations.
\end{theorem}

We prove the \hyperref[thm_cut]{main theorem} at the end of Section~\ref{sec_plan} by combining Theorems~\ref{thm_signed} and~\ref{thm_reduction}.

\paragraph{How the reduction uses the solver.}
Appendix~\ref{sec_cut_proof} reduces the input to a normalized graph and repeats the procedure of Corollary~\ref{cor_normalized} independently $O(\log(2/\delta))$ times.
Each run uses a tolerance $\xi\asymp\max\{\eps,m^{-2}\}$.
For the coincidence probability $s$ of the normalized graph, use Lemma~\ref{lem_s} in Appendix~\ref{sec_coincidence} to compute a dyadic $\bar s\in[s/2,s]$ and set $H=\lceil\log_2(2/\bar s)\rceil$.
The table gives the calls made in one run.
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
Condition & Signed graphs passed to the solver & Calls & $K_f$ & $s'$ \\
\midrule
$\bar s\le\xi H^{3/2}$ & Original graph with all signs negative & $1$ & $\Theta(1/\xi)$ & $s$\\
$\bar s>\xi H^{3/2}$ & Chosen by multiplicative weights & $O(H)$ & $\Theta(H/s)$ & $O(s)$\\
\bottomrule
\end{tabular}
\end{center}
In the second case each round of Algorithm~\ref{alg_game} calls an oracle that solves one signed SDP and estimates the values of the perimeter constraints.
These estimates determine the distribution over triples in the next round.
The graph remains fixed during each call.

Sections~\ref{sec_homotopy}-\ref{sec_steps} develop the signed SDP solver, with the proof of Theorem~\ref{thm_signed} in Section~\ref{sec_scales}.
Section~\ref{sec_plan} and Appendix~\ref{sec_cut_proof} prove Theorem~\ref{thm_reduction}.

\Needspace{17\baselineskip}
\subsection{Reweighting the signed SDP}\label{sec_reweight}

The graph fixes the normalized weighted degrees $\pi_i$ in~\eqref{eq_signed}.
We choose weights $w_i>0$ and make a single change of variables
\[
 u_i=\sqrt{w_i}\,v_i,\qquad \|u_i\|_2^2\le w_i .
\]
Let $X$ be the Gram matrix of the $u_i$, so $X_{ii}\le w_i$.
After division by $Z>0$, the objective is $C\bullet X+\sum_i d_i(w_i-X_{ii})$, where $C\bullet X=\Tr(CX)$ and
\begin{equation}\label{eq_scale}
 C_{ii}=\frac{\pi_i}{2Z w_i},\qquad
 C_{ij}=\frac{\sum_{e=ij}\sigma_e c_e}{4Z\sqrt{w_iw_j}}\quad(i\ne j),\qquad
 d_i=\frac{(1/2+\kappa)\pi_i}{Z w_i}.
\end{equation}
We take $|C|$ and $\sqrt w$ entrywise.

\begin{lemma}[Reweighting]\label{lem_scale}
For any normalized signed graph as above, one can compute $w_i>0$ and $1\le Z\le36$ in $O(mL)$ word operations such that
\begin{equation}\label{eq_weight_bounds}
 \sum_i w_i=1,\qquad 0\preceq C\preceq I,\qquad
 |C|\sqrt w\le\sqrt w,\qquad 0<d_i\le1 .
\end{equation}
The weights also satisfy
\begin{equation}\label{eq_walk_bounds}
 w_i\ge\frac1Z\max\left\{\pi_i,\frac{\sqrt{\pi_i}}{\sum_j\sqrt{\pi_j}}\right\},
 \qquad P^\top w\le10w .
\end{equation}
Each ratio $Z w_i/\pi_i$ is an integer power of two.
\end{lemma}

Appendix~\ref{sec_weights} gives the construction and proof.
Steurer's degree reweighting~\cite{steurer} ($w_i=\pi_i$, $Z=1$) already gives the bounds~\eqref{eq_weight_bounds} used by the predictor and corrector.
We need~\eqref{eq_walk_bounds} to bound the cost of the matrix products in Appendix~\ref{sec_products}.
The lower bound on $w_i$ controls the sampling variance, and $P^\top w\le10w$ helps bound the condition number of the linear systems.

\subsection{The dual prices}

Write $\diag X$ for the diagonal of $X$ and $\diag y$ for the diagonal matrix with entries $y_i$.
To derive the dual, introduce the slack variables $a_i=w_i-X_{ii}\ge0$ and write $\diag X+a=w$.

\begin{lemma}\label{lem_dual}
For the weights and scalar of Lemma~\ref{lem_scale}, the optimum of~\eqref{eq_signed} satisfies
\begin{equation}\label{eq_dual}
 \omega:=\frac{J^*}{Z}
 =\max_{\substack{X\succeq 0,\ a\ge0\\\diag X+a=w}}\big(C\bullet X+d^\top a\big)
 =\min_{\substack{\diag y\succeq C\\ y\ge d}}w^\top y .
\end{equation}
\end{lemma}

\begin{proof}
The change of variables in Section~\ref{sec_reweight} gives $X_{ij}=\sqrt{w_i w_j}\ip{v_i}{v_j}$ and $a_i=w_i(1-\|v_i\|_2^2)$.
By~\eqref{eq_scale},
\[
 Z(C\bullet X+d^\top a)
 =\frac12\sum_{e=ij\in E}c_e\sigma_e\ip{v_i}{v_j}
   +\sum_i\pi_i\left(\frac12+\kappa(1-\|v_i\|_2^2)\right)=J(v).
\]
Conversely, factoring any feasible $X$ and dividing row $i$ of the factor by $\sqrt{w_i}$ gives vectors of norm at most one.
The Lagrangian for $\diag X+a=w$ is
\[
 w^\top y+(C-\diag y)\bullet X+(d-y)^\top a .
\]
Its supremum over $X\succeq0$, $a\ge0$ is finite exactly under the stated dual constraints.
Strong duality follows by strict feasibility at $X=\diag(w)/2$, $a=w/2$.
\end{proof}

We call $y$ a feasible price if $\diag y\succeq C$ and $y\ge d$.
Then $J^*=Z\omega\le Z w^\top y$.
On the original graph with all signs negative this also bounds $\PER$ from above.

\section{The soft dual and its homotopy}\label{sec_homotopy}

To solve the signed SDP~\eqref{eq_signed}, we approximate its dual in~\eqref{eq_dual}.
We fix $w,Z,C,d$ and scale the dual prices by $\theta>0$.
Then $\theta\omega$ is the minimum of $w^\top x$ subject to $\diag x\succeq\theta C$ and $x\ge\theta d$.
We keep the lower bounds and penalize positive eigenvalues of $\theta C-\diag x$ by the trace exponential.
Define
\begin{equation}\label{eq_homotopy}
 \Psi_\theta(x)=w^\top x+\Tr e^{\theta C-\diag x},\qquad
 \Psi_\theta^*=\min_{x\ge\theta d}\Psi_\theta(x),\qquad
 G_\theta(x)=e^{(\theta C-\diag x)/2}.
\end{equation}
In the unscaled variable $z=x/\theta$ we thus minimize
\[
 \frac{\Psi_\theta(\theta z)}{\theta}
 =w^\top z+\frac{1}{\theta}\Tr e^{\theta(C-\diag z)},\qquad z\ge d .
\]
The gradient is given by the squared row norms of $G_\theta(x)\in\R^{n\times n}$,
\begin{equation}\label{eq_gradient}
 (\nabla\Psi_\theta(x))_i=w_i-\|G_\theta(x)_{i,:}\|_2^2 .
\end{equation}
At a minimum, each squared row norm equals $w_i$ unless $x_i=\theta d_i$.
In that case the slack variable $a_i$ in~\eqref{eq_dual} accounts for the difference.
The following lemma adapts the entropy estimate of Cai and Lindsey~\cite[Lemma~1]{cai-lindsey-dual} to these slack variables.

\begin{lemma}\label{lem_homotopy}
The function $\Psi_\theta$ is strictly convex and attains its minimum on $x\ge\theta d$ at a unique $x_\theta^*$, which depends continuously on $\theta>0$.
For $x^*=x_\theta^*$ put
\[
 y^*=x^*/\theta,\qquad X=G_\theta(x^*)^2,\qquad a=w-\diag X .
\]
Then $y^*$ and $(X,a)$ are dual and primal feasible in~\eqref{eq_dual}, respectively, and
\begin{equation}\label{eq_exact_gap}
 C\bullet X+d^\top a\ \le\ \omega\ \le\ w^\top y^*
 \ \le\ \Psi_\theta^*/\theta
 \ \le\ C\bullet X+d^\top a+\frac{1+\log n}{\theta}.
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{sec_homotopy_proof}.
The path $\theta\mapsto x_\theta^*$ is the homotopy we follow.

The algorithm only approximates the minimum.
For prediction we represent a feasible price $y$ by the shifted point $x=\theta y+L\one$.
The shift bounds the trace term by $ne^{-L}$.
Call $x$ \emph{admissible at $\theta$} if
\begin{equation}\label{eq_start}
 \diag x-\theta C\succeq L I,\qquad
 \theta d+L\one\le x\le(6\theta+L)\one .
\end{equation}
This is equivalent to feasibility of $y=(x-L\one)/\theta$ together with $y\le6\one$.
Write $\mathcal E_\theta(x)=\Psi_\theta(x)-\Psi_\theta^*$.

\begin{lemma}\label{lem_predict}
For $x$ admissible at $\theta$ the price $y=(x-L\one)/\theta$ satisfies
\begin{equation}\label{eq_approx_price}
 0\le \theta(w^\top y-\omega)
 \le\mathcal E_\theta(x)
 \le\theta(w^\top y-\omega)+L+ne^{-L}.
\end{equation}
Keeping $y$ fixed gives a prediction $x'=2\theta y+L\one=2x-L\one$ admissible at $2\theta$, with
\begin{equation}\label{eq_predict}
 \mathcal E_{2\theta}(x')\le2\mathcal E_\theta(x).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem_homotopy}, $0\le\Psi_\theta^*-\theta\omega\le1+\log n\le L/2$.
The trace term at $x$ is at most $ne^{-L}$ by~\eqref{eq_start}, which proves~\eqref{eq_approx_price}.
For the prediction, put $B=\theta C-\diag x$.
Each eigenvalue $\lambda$ of $B$ satisfies $2\lambda+L\le\lambda$.
Since $2\theta C-\diag x'=2B+LI$, the trace term cannot increase.
It follows that $\Psi_{2\theta}(x')\le2\Psi_\theta(x)-L$.
Now use $2\Psi_\theta^*-L\le2\theta\omega\le\Psi_{2\theta}^*$.
\end{proof}

At $\theta=KL$, an admissible price with $\mathcal E_\theta(x)=O(L)$ therefore gives a dual bound within $O(1/K)$ of $\omega$.
For the primal solution we use samples from several prices visited by the corrector.

\section{Approximating the exponential factor}\label{sec_approx}

The corrector needs products of $G_\theta(x)$ with random sign vectors.
It also changes the scale of individual coordinates when a price moves too quickly.
For a positive diagonal matrix $D=\diag(D_i)$ define
\begin{equation}\label{eq_trace}
 A(x,D)=D^{-1/2}(\diag x-\theta C)D^{-1/2},\qquad
 G_{\theta,D}(x)=D^{-1/2}e^{-A(x,D)/2}.
\end{equation}
Thus $G_{\theta,I}=G_\theta$.
For fixed $D$ let
\begin{equation}\label{eq_rescaled}
 \Psi_{\theta,D}(x)=w^\top x+\Tr e^{-A(x,D)}.
\end{equation}
As in~\eqref{eq_gradient}, $(\nabla\Psi_{\theta,D}(x))_i=w_i-\|G_{\theta,D}(x)_{i,:}\|_2^2$.
The corrector starts with $D=I$ at every call.
The intermediate prices can leave the set in~\eqref{eq_start}.
The following theorem allows a negative lower spectral bound during a call.

\begin{theorem}\label{thm_products}
Fix a signed graph as in Section~\ref{sec_dual}, a scale $\theta=KL$ and constants $c,C_A>0$.
The algorithm prepares the graph in $O(mL)$ operations and the coefficients for a scale in $O(KL^2)$ operations.
It then accepts any dyadic $x,D$ with $O(L)$ bits per entry satisfying
\begin{equation}\label{eq_spectrum}
 x\ge\theta d,\qquad 1\le D_i\le L,\qquad
 -2LI\preceq A(x,D)\preceq C_A\theta I .
\end{equation}
Given $x,D$ and $b\in\{-1,1\}^n$, the algorithm returns $\widehat a$ with
\begin{equation}\label{eq_product_error}
 \Pr\big(\|\widehat a-G_{\theta,D}(x)b\|_2>2^{-cL}\big)\le2^{-cL}.
\end{equation}
The number of word operations per product is bounded on every run by
\begin{equation}\label{eq_product}
 O\big(mL^2(1+\sqrt{Ks'})\big).
\end{equation}
The constants may depend on $c$ and $C_A$.
\end{theorem}

We outline the approximation here and give the proof in Appendix~\ref{sec_products}.
We use a polynomial in a shifted inverse, as in rational approximations of the exponential with a repeated real pole~\cite{ssv,osv}.
Use Lemma~\ref{lem_s} to compute a dyadic $h\in[s'/2,s']$ for the signed graph in $O(mL)$ word operations.
Define
\begin{equation}\label{eq_transform}
 \bar A=(A+2LI)/2,\qquad F=(\bar A+LI)/\theta,\qquad p=L+\theta h .
\end{equation}
Then
\begin{equation}\label{eq_cayley}
 e^{-A/2}=e^L e^{-\bar A},\qquad
 (pI-\bar A)(pI+\bar A)^{-1}=\frac{2p}{\theta}(F+hI)^{-1}-I .
\end{equation}
Since $\bar A\succeq0$, the matrix $(pI-\bar A)(pI+\bar A)^{-1}$ has spectrum in $[-1,1]$.
We approximate $e^{-\bar A}$ by a polynomial of degree $O(\sqrt{pL})$ in that matrix, expressed in the Chebyshev basis.
The choice $h\asymp s'$ permits one product by $(F+hI)^{-1}$ in $O(mL)$ word operations.
Since $\sqrt{pL}=L\sqrt{1+Kh}$, this gives~\eqref{eq_product}.
The coefficients of the expansion depend on the graph and the scale and can be reused for all prices and all $D$ at that scale.

\section{The predictor-corrector scheme}\label{sec_scales}

For the error bound in Theorem~\ref{thm_signed}, fix $K_{\max}/K_f$ to be a sufficiently large power of two.
Algorithm~\ref{alg_scales} follows the homotopy~\eqref{eq_homotopy} with $N_0$ corrections per scale, where $N_0$ is an absolute constant.
Between scales it doubles $\theta$ while keeping $y=(x-L\one)/\theta$ fixed, as in Lemma~\ref{lem_predict}.
Calls at the same scale share the coefficients of Theorem~\ref{thm_products}.
Only the last call needs to form the primal vectors.

\begin{algorithm}[H]
\caption{Predicting and correcting prices for the signed SDP}\label{alg_scales}
\begin{algorithmic}[1]
\State Compute $w,Z$ by Lemma~\ref{lem_scale} and form $C,d$ by~\eqref{eq_scale}
\State $x\gets 2L\one$
\For{$\theta=L,2L,4L,\ldots,K_{\max} L$}
  \For{$j=1,\ldots,N_0$}
    \State $(x,v)\gets\Call{CorrectPrice}{x,\theta}$
  \EndFor
  \State \textbf{if} $\theta<K_{\max} L$ \textbf{then} $x\gets 2x-L\one$ \Comment{Predict at $2\theta$}
\EndFor
\State \Return $v$ and $B'=\min\{1+\kappa,\,Z w^\top(x-L\one)/(K_{\max} L)\}$
\end{algorithmic}
\end{algorithm}

\begin{lemma}[One correction]\label{lem_correct}
Let $\theta=KL$ and let $x_0$ be admissible at $\theta$, with dyadic entries of $O(L)$ bits.
Write $(x',v)=\textnormal{\textsc{CorrectPrice}}(x_0,\theta)$ and let $\mathcal G$ be the event that $x'$ is admissible at $\theta$.
For absolute constants $\rho\in(0,1)$ and $C_0>0$,
\begin{align}
 \Pr(\mathcal G^c)&\le 2^{-L/4},\label{eq_admissible_out}\\
 \E[\one_{\mathcal G}\mathcal E_\theta(x')]&\le\rho\,\mathcal E_\theta(x_0)+C_0L,\label{eq_correct_dual}\\
 \E[\theta(\omega-J(v)/Z)]&\le C_0(\mathcal E_\theta(x_0)+L).\label{eq_correct_primal}
\end{align}
On every run $x'$ is dyadic with $O(L)$ bits per coordinate and satisfies the coordinate bounds in~\eqref{eq_start}.
The $v_i$ are dyadic with norm at most one and dimension $O(KL/\ell_K)$.
The work is $O(mK L^3(1+\sqrt{Ks'})/\ell_K)$.
\end{lemma}

Section~\ref{sec_steps} describes the corrector and Appendix~\ref{sec_contraction} proves Lemma~\ref{lem_correct}.

\begin{proof}[Proof of Theorem~\ref{thm_signed}]
We first bound the error of Algorithm~\ref{alg_scales} in terms of its final scale $K_{\max}L$.
At $\theta=L$ the initial $x=2L\one$ corresponds to $y=\one$, which is feasible by~\eqref{eq_weight_bounds}.
Thus $x$ is admissible and $\mathcal E_L(x)=O(L)$ by~\eqref{eq_approx_price}.
In the analysis retain a history as long as every correction has returned an admissible price.
Every prediction preserves admissibility by Lemma~\ref{lem_predict}.

Let $e$ denote the expectation of $\mathcal E_\theta(x)$ multiplied by the indicator of the histories retained so far.
By conditioning on the history before each call and using~\eqref{eq_correct_dual}, one correction sends $e$ to at most $\rho e+C_0L$.
A prediction at most doubles $e$ by~\eqref{eq_predict}.
Thus if $e_K$ denotes $e$ at the start of scale $KL$, then
\[
 e_{2K}\le2\rho^{N_0} e_K+\frac{2C_0L}{1-\rho}.
\]
Choose $N_0$ so that $2\rho^{N_0}\le1/2$.
It follows by induction that $e=O(L)$ before and after every correction.

Write $\mathcal H$ for the event that the history is retained through the final call.
A union bound using~\eqref{eq_admissible_out} gives $\Pr(\mathcal H^c)\le N_0\ell_{K_{\max}}2^{-L/4}\le2^{-L/8}$.
On $\mathcal H$ the returned bound is at least $J^*$ since $J^*\le1+\kappa$.
By~\eqref{eq_approx_price} at the final price and~\eqref{eq_correct_primal} at the start of the final call,
\[
 \E[\one_{\mathcal H}(B'-J^*)]
 +\E[\one_{\mathcal H}(J^*-J(v))]
 \le \frac{Z}{K_{\max} L}\,O(L)=O(1/K_{\max}).
\]
Here $Z\le36$ by Lemma~\ref{lem_scale} and the primal gap is nonnegative.
The coordinate bounds, vector norm bounds and work limits apply even on discarded histories, as detailed in Appendix~\ref{sec_finite}.
The coordinate bounds give $0\le B'\le1+\kappa$.
Since $J(v)\ge0$ and $K_{\max}\le 2^{L/100}$, the discarded histories contribute at most $(1+\kappa)2^{-L/8}\le 2/K_{\max}$ to the expected positive gap.
Thus for an absolute constant $A\ge1$ independent of $K_{\max}$,
\[
 \E\big[(B'-J(v))_+\big]\le A/K_{\max}.
\]
Taking $K_{\max}/K_f$ to be the smallest power of two at least $A$ gives~\eqref{eq_signed_out}.

For $K\le K_{\max}$ we have $\ell_{K_{\max}}/\ell_K=1+\log_2(K_{\max}/K)/\ell_K=O(\sqrt{K_{\max}/K})$.
Thus the sum of the costs in Lemma~\ref{lem_correct} over all scales is at most a constant times the cost at $K_{\max}$.
Since $K_{\max}\asymp K_f$ and $\ell_{K_{\max}}\asymp\ell_{K_f}$, this gives~\eqref{eq_signed_work} and the stated dimension bound.
The output coordinates and $B'$ use $O(L)$ bits per numerator and denominator by Appendix~\ref{sec_finite}.
\end{proof}

\section{The corrector}\label{sec_steps}

A call to \textsc{CorrectPrice} keeps $\theta$ fixed.
It starts with $D=I$ and a vector $p=0$ of discounted sums.
We use $p_i$ to decide how far to move the price at vertex $i$.
To see how one sample suffices for all vertices, fix $x,D$ and draw a vector $b$ of independent uniform signs.
For $a=G_{\theta,D}(x)b$ we have $\E bb^\top=I$ and hence
\begin{equation}\label{eq_diagonal}
 \E a_i^2=\frac{(e^{-A(x,D)})_{ii}}{D_i},\qquad
 \E\left[\frac{a_i^2}{w_i}-1\right]=-\frac{(\nabla\Psi_{\theta,D}(x))_i}{w_i}.
\end{equation}
Random probing for the diagonal was studied by Bekas, Kokiopoulou and Saad~\cite{bekas}.
Equation~\eqref{eq_diagonal} uses the square-root estimator of Lindsey~\cite[Section 3.1]{lindsey-entropy}, with a diagonal rescaling.

\Needspace{10\baselineskip}
\subsection{The price update}

Write $K=\theta/L$.
Let $V\asymp\ell_K$ be a power of two bounding the proposed change of each price.
The number of steps $T$, the step size $\eta$ and the discount factor $\lambda$ are
\begin{equation}\label{eq_speed}
 T=\theta/V,\qquad \eta=V/T,\qquad \lambda=1-1/T .
\end{equation}
To motivate the update, consider first a step with fixed $D$, without any clipping, projection or additional correction.
For a fresh sign vector $b_t$ the step would be
\[
 x_{t+1}=x_t+\eta\lambda p_t,\qquad
 a_t=G_{\theta,D}(x_{t+1})b_t,\qquad
 p_{t+1,i}=\lambda p_{ti}+a_{ti}^2/w_i-1 .
\]
By~\eqref{eq_diagonal}, $p_t$ accumulates estimates of the negative gradient divided coordinatewise by $w$.
Large estimates at one vertex can move its price too far.

Algorithm~\ref{alg_step} predicts a price by clipping a multiple of $p$ in each coordinate and imposing the lower bound $\theta d$.
It draws one sample at the predicted price.
The price also receives a nonnegative correction $z_{ti}$ that increases with the sampled square up to a cap.
For the discounted sum and the primal vectors we reduce the largest sample entries by the same factors.
If $\widetilde x_{ti}=\theta d_i$, the slack variable in~\eqref{eq_dual} can supply any missing squared norm.
Finally, if the proposed motion of a coordinate becomes too large for its scale $D_i$, we increase $D_i$ and reset that coordinate of $p$.
These operations are all scalar once we have the sampled column.

The multiplier $\chi$ decreases from one to zero in equal steps on successive dyadic intervals.
Appendix~\ref{sec_parameters} specifies $\chi$, $V$ and the absolute constant $M$.
Write $[a]_{[l,h]}=\min\{h,\max\{l,a\}\}$.
All assignments indexed by $i$ are made for every vertex, and $D_{ti}$ denotes diagonal entry $i$ of $D_t$.

\begin{algorithm}[H]
\caption{\textsc{CorrectPrice}$(x_0,\theta)$}\label{alg_step}
\begin{algorithmic}[1]
\State $p_0\gets0$, \quad $D_0\gets I$
\For{$t=0,\ldots,T-1$}
  \State $u_{ti}\gets[\eta\lambda p_{ti}]_{[-V,V]}$, \quad $\widetilde x_t\gets\max\{x_t+u_t,\theta d\}$
  \State Draw a vector $b_t$ of $n$ fresh independent uniform signs
  \State $a_t\gets G_{\theta,D_t}(\widetilde x_t)b_t$, \quad $s_{ti}\gets a_{ti}^2/w_i$
  \State $f_{ti}\gets\chi(s_{ti})a_{ti}$, \quad $\bar s_{ti}\gets\max\{f_{ti}^2/w_i,\one_{\{\widetilde x_{ti}=\theta d_i\}}\}$
  \State $z_{ti}\gets\tfrac14\min\{D_{ti},\eta s_{ti}^2\}$, \quad $p_i^\circ\gets\lambda p_{ti}+\bar s_{ti}-1$
  \State $(p_{t+1,i},D_{t+1,i})\gets
     \begin{cases}
       (0,\min\{MV,2M\eta\lambda |p_i^\circ|\}) & \text{if }D_{ti}<MV\text{ and } M\eta\lambda |p_i^\circ|> D_{ti},\\
       (p_i^\circ,D_{ti}) & \text{otherwise}
     \end{cases}$
  \State $x_{t+1}\gets\widetilde x_t+z_t+L(D_{t+1}-D_t)\one$
\EndFor
\State $x_{\rm out}\gets x_T+LD_T\one$
\State \Return $\operatorname{Prepare}_\theta(x_{\rm out})$ and the vectors from~\eqref{eq_vectors} rounded as below
\end{algorithmic}
\end{algorithm}

The $T\asymp KL/\ell_K$ products in Algorithm~\ref{alg_step} are computed by Theorem~\ref{thm_products}.
Multiplying~\eqref{eq_product} by $T$ gives the work bound in Lemma~\ref{lem_correct}.
The final shift by $LD_T\one$ ensures that $\diag x_{\rm out}\succeq\theta C$ whenever $A(x_T,D_T)\succeq-LI$.
For any $z$ with $z/\theta$ a feasible price, $\operatorname{Prepare}_\theta(z)$ bounds the coordinates, rounds them up and adds $L\one$.
The result $x'$ is admissible at $\theta$ and satisfies $w^\top(x'-L\one)\le w^\top z+L/8$.
Lemma~\ref{lem_prepare} gives the construction.

\subsection{The primal vectors}

The same samples give the primal solution without another exponential product.
For each vertex form the vector
\begin{equation}\label{eq_vectors}
 v_i^{\rm out}=\frac{(f_{0i},\ldots,f_{T-1,i})}{\sqrt{w_i\sum_{t<T}\bar s_{ti}}} .
\end{equation}
Use zero when the denominator vanishes.
The definition of $\bar s_{ti}$ implies $\|v_i^{\rm out}\|_2\le1$.
We shrink and round these vectors to dyadic rows of norm at most one with total change in objective at most $2^{-L}$, as described in Appendix~\ref{sec_finite}.

To see the connection with the price updates, let $r_t^{\rm del}=p^\circ-p_{t+1}$ be the vector removed by the resets at step $t$.
Summing the update of $p$ gives
\begin{equation}\label{eq_final_momentum}
 \sum_{t<T}(\bar s_{ti}-1)
 = p_{Ti}+\frac1T\sum_{t<T}p_{ti}+\sum_{t<T}r_{ti}^{\rm del}.
\end{equation}
Multiplying the left side by $w_i$ gives the difference between the squared denominator in~\eqref{eq_vectors} and $T w_i$.
The same identity holds for the first $j$ samples, with $p_j$ in place of $p_T$ and $1/T$ unchanged.

\paragraph{Analysis.}
Lemma~\ref{lem_drift} bounds the expected change of a potential formed from $\Psi_{\theta,D}$ and a convex function of $p$.
Lemma~\ref{lem_primal} uses~\eqref{eq_final_momentum} for each prefix of the samples to compare the value of the normalized rows with the average price during the call.
Appendix~\ref{sec_contraction} combines the two estimates to prove Lemma~\ref{lem_correct}.

\section{Obtaining a cut}\label{sec_plan}

Fix a normalized graph and a solver with the output guarantees of Theorem~\ref{thm_signed}.
Recall $s$ from~\eqref{eq_s} and $\bar s\in[s/2,s]$, $H=\lceil\log_2(2/\bar s)\rceil$ from Section~\ref{sec_reduction}.
We use multiplicative weights to improve the approximation ratio by $\Omega(s/H)$.
As $s$ decreases, this gain shrinks and the cost increases.
Corollary~\ref{cor_normalized} uses a single signed SDP for small $s$.

Algorithm~\ref{alg_game} assigns weights to the perimeter inequalities indexed by
\begin{equation}\label{eq_triples}
 \mathcal T=\{(i,j,l):j\ne l,\ P_{ij}\ge\bar s/8,\ P_{il}>0\},\qquad
 \alpha_{ijl}=\pi_iP_{ij}P_{il}.
\end{equation}
There are at most $8/\bar s$ choices of $j$ per vertex, so $|\mathcal T|\le16m/\bar s$.
We have $\sum_{u\in\mathcal T}\alpha_u\le1$.

\subsection{An oracle for multiplicative weights}\label{sec_mw_oracle}

Put $\mathcal I=\mathcal T\cup\{0\}$, set $H_0(v)=0$ and use~\eqref{eq_per} also for vectors of norm at most one.
Let $J$ be the objective~\eqref{eq_signed} on the original graph with all signs negative.
Set $b=c_b\bar s/H$ for a sufficiently small positive dyadic constant $c_b$.
For a distribution $p$ on $\mathcal I$ define
\begin{equation}\label{eq_payoff}
 F_p(v)=J(v)+b\sum_{u\in\mathcal I}p_u H_u(v).
\end{equation}
Concentrating $p$ on $0$ gives $F_p=J$.
For every $p$, each feasible solution of the perimeter SDP satisfies $F_p(v)\ge J(v)$, so $\max_v F_p(v)\ge\PER$.
The oracle seeks a best response to $p$, that is, a maximizer of $F_p$.
For the analysis it suffices to compare $F_p(v)$ with an upper bound on $\PER$.

\paragraph{Oracle specification.}
Given a distribution $p$ on $\mathcal I$ with a common denominator of $O(L)$ bits, $\textsc{Oracle}(p)$ returns $(v,B,h)$.
The vectors $v_i$ have norm at most one and dimension $O(L/s)$.
The oracle gives a candidate upper bound $B\le2$ on $\PER$ and estimates $h_u\in[-2,4]$ of $H_u(v)$ for all $u\in\mathcal I$.
The entries of $v$ and $h$ are dyadic with $O(L)$ and $O(1)$ bits, respectively, and $B$ has an $O(L)$-bit numerator and denominator.
Each call uses fresh randomness and satisfies
\begin{equation}\label{eq_mw_oracle}
 \Pr\!\left(B<\PER\ \text{or}\ \max_{u\in\mathcal I}|h_u-H_u(v)|>10^{-3}\right)\le 2^{-L/16},
 \qquad \E[(B-F_p(v))_+]\le 10^{-4}b .
\end{equation}
For $0<a<1$ let $K(a)$ be the smallest power of two at least $10^6/a$.
Lemma~\ref{lem_mw_oracle} in Appendix~\ref{sec_game} implements the oracle with one solver call at $K_f=K(b)\asymp H/s$ on a signed graph with $O(m)$ edges and $s'=O(s)$, plus $O(mL^2/s)$ word operations.

\subsection{The multiplicative weights algorithm}

In round $t$ we call the oracle on the current distribution $p_t$ and increase the weight of each inequality with $h_{tu}<0$.
Take a sufficiently small positive dyadic constant $\gamma\le1/8$ and $R=C_R H$ for a sufficiently large integer $C_R$.
After the last round we combine the vectors and take the smallest upper bound.

To apply a rounding procedure with tolerance $r\in(0,1)$, we generate the trials of Lemma~\ref{lem_many} with $p_0=r$ and $\nu=1/16$ and keep the heaviest cut.
If one trial has expected weight $\mu$, the heaviest cut has weight at least $\mu-r$ with probability at least $7/8$ (Appendix~\ref{sec_trials}).

\begin{algorithm}[H]
\caption{Multiplicative weights for the perimeter inequalities}\label{alg_game}
\begin{algorithmic}[1]
\State $a_0\gets1$, \quad $a_u\gets 2^{\lfloor\log_2\alpha_u\rfloor}$ for $u\in\mathcal T$
\For{$t=1,\ldots,R$}
 \State $p_t\gets a/\sum_{u\in\mathcal I}a_u$
 \State $(v^t,B_t,h_t)\gets\Call{Oracle}{p_t}$
 \State $a_u\gets a_u(1-\gamma h_{tu})$ for all $u\in\mathcal I$
\EndFor
\State Form $v$ by shrinking and rounding $R^{-1/2}[\,v^1\ \cdots\ v^R\,]$ as in Appendix~\ref{sec_mw_analysis}
\State Apply the four rounding procedures of Appendix~\ref{sec_round} to $v$ with tolerance $b/128$
\State \Return the heaviest cut $S$ and $B=\min_{1\le t\le R}B_t$
\end{algorithmic}
\end{algorithm}

\begin{theorem}\label{thm_mwu}
Given any oracle as in Section~\ref{sec_mw_oracle}, Algorithm~\ref{alg_game} uses $O(H)$ oracle calls and $O(m L^3 H/s)$ additional word operations on a normalized graph.
With probability at least $3/4$ it returns a cut $S$ and a number $B$ satisfying
\begin{equation}\label{eq_mwu}
 \PER\le B\le2,\qquad \cut(S)\ge\left(\GW+c_{\rm MW}\frac{s}{H}\right) B
\end{equation}
for an absolute $c_{\rm MW}>0$.
With the oracle of Lemma~\ref{lem_mw_oracle}, each round makes one solver call with $K_f=k=K(b)\asymp H/s$ on a signed graph with $O(m)$ edges and $s'=O(s)$.
The work outside the solver calls is $O(mk L^3)$.
With the solver of Theorem~\ref{thm_signed} the total work is $O(m L^3 H^{3/2}/s)$.
\end{theorem}

\Needspace{6\baselineskip}
\begin{proof}
Let $\mathcal B(v)=\{u\in\mathcal T:H_u(v)<-1/20\}$ and $\alpha(\mathcal B(v))=\sum_{u\in\mathcal B(v)}\alpha_u$.
By Lemma~\ref{lem_game}, with probability at least $15/16$ we have $\PER\le B\le2$, $J(v)\ge B-b/100$, and
\[
 \alpha(\mathcal B(v))>2^{-14}s^2\quad\Longrightarrow\quad J(v)\ge B+b/25 .
\]
Condition on this event.
If $\alpha(\mathcal B(v))>2^{-14}s^2$, we use the stronger bound on $J(v)$.
The rounding of Lemma~\ref{lem_deficit} has expected weight at least $\GW J(v)\ge\GW B+\GW b/25$.
Otherwise Lemma~\ref{lem_round} gives expected weight at least $\GW J(v)+c_5s/H\ge\GW B+3b$ for one procedure, since $4b\le c_5s/H$.

Thus with conditional probability at least $7/8$ the heaviest cut satisfies
\[
 \cut(S)\ge\GW B+\GW b/25-b/128\ge\GW B+b/100 ,
\]
where $\GW\ge2/\pi$.
Since $b\ge c_b s/(2H)$ and $B\le2$, this proves~\eqref{eq_mwu} with $c_{\rm MW}=c_b/400$ and success probability at least $(15/16)(7/8)>3/4$.

Lemma~\ref{lem_other_work} bounds the work outside the oracle.
By Lemma~\ref{lem_mw_oracle}, the $O(H)$ oracle calls add $O(mHL^2/s)$ operations outside the solver.
As $\ell_k\asymp H$ and $ks'=O(H)$, each of the $O(H)$ calls costs $O(m L^3 k/\sqrt H)$ by~\eqref{eq_signed_work}.
Summing gives the claimed bound.
\end{proof}

\paragraph{Comparison with Cohen-Addad et al.}
Fix an integer $\Delta\ge 1$ and $0<\eta<1/2$.
In the notation of~\eqref{eq_s}, a graph is \emph{$\Delta$-narrow}~\cite[Definitions~3.2 and~3.3]{caglp} if, with probability greater than $\eta$ over $i\sim\pi$, there is a set $U$ of at most $\Delta$ neighbors of $i$ with $\sum_{j\in U}P_{ij}>\eta$.
On these graphs, Cohen-Addad et~al.~\cite[Theorem~3.7]{caglp} obtain an expected approximation ratio of $\GW+\widetilde\Omega(\eta^5/\Delta^2)$ without predictions about the optimal cut.
For each such $i$, Cauchy-Schwarz gives $\sum_j P_{ij}^2\ge(\sum_{j\in U}P_{ij})^2/\Delta>\eta^2/\Delta$.
Averaging over $i\sim\pi$ gives $s\ge\eta^3/\Delta$.
Since $H\asymp\log(2/s)$, Theorem~\ref{thm_mwu} gives an approximation ratio of $\GW+\Omega\bigl(\frac{\eta^3}{\Delta\log(2\Delta/\eta^3)}\bigr)$ with probability at least $3/4$.

\subsection{Proof of the main theorem}

\begin{corollary}\label{cor_normalized}
Let $\xi\in(0,1/4)$ be a dyadic number with $O(\log(2m))$ bits.
On a normalized graph we can find a cut $S$ and a number $B$ such that, with probability at least $3/4$,
\begin{equation}\label{eq_normalized}
 \PER\le B\le 2,\qquad
 \cut(S)\ge \left(\GW+c\,\frac{s}{\log_2^{3/2}(2/s)}-\xi\right) B
\end{equation}
for an absolute $c>0$.
The graph and $\xi$ determine $k=O(1/\xi)$ and the number $R_0=O(\ell_k)$ of solver calls, all with $K_f=k$.
Writing $s'_j$ for the coincidence probability in call $j$, we have
\begin{equation}\label{eq_normalized_calls}
 \sum_{j=1}^{R_0}\frac{k(1+\sqrt{k s'_j})}{\ell_k}=O(1/\xi).
\end{equation}
The work outside the calls is $O(mk L^3)$.
\end{corollary}

\begin{proof}
A uniformly random cut gives $\PER\ge1/2$.
We consider two cases.

\paragraph{Case $\bar s\le\xi H^{3/2}$.}
Call the solver once on the original graph with all signs negative and $K_f=k=K(\xi)$, obtaining $(v,B)$.
By~\eqref{eq_signed_out} and Markov's inequality, $\PER\le B\le2$ and $J(v)\ge B-\xi/16$ except with probability at most $2^{-L/8}+16/10^6\le1/16$.
The rounding of Lemma~\ref{lem_deficit} has expected weight at least $\GW J(v)$.
Apply it with tolerance $\xi/16$.
With probability at least $3/4$ we obtain a valid bound $B$ and
\[
 \cut(S)\ge\GW B-\xi/8\ge(\GW-\xi/4)B .
\]
This implies~\eqref{eq_normalized} for sufficiently small $c$, since $s\le2\xi H^{3/2}$ and $H\asymp\log_2(2/s)$.

Here $k\asymp1/\xi$ and $s'_1=s$.
If $s\le\xi$ then $ks=O(1)$.
Otherwise $H=O(\ell_k)$ and $ks=O(H^{3/2})$.
Thus $(1+\sqrt{ks})/\ell_k=O(1)$ in both cases, proving~\eqref{eq_normalized_calls}.
Lemma~\ref{lem_other_work} bounds the work outside the call.

\paragraph{Case $\bar s>\xi H^{3/2}$.}
Run Algorithm~\ref{alg_game}.
Theorem~\ref{thm_mwu} implies~\eqref{eq_normalized} since $H\asymp\log_2(2/s)$.
It gives $R_0=O(H)=O(\ell_k)$ calls with $k\asymp H/s=O(1/\xi)$ and the required work outside them.
Since $s'_j=O(s)$, the sum in~\eqref{eq_normalized_calls} is $O(Hk\sqrt H/\ell_k)=O(H^{3/2}/s)=O(1/\xi)$.
\end{proof}

\begin{proof}[Proof of the {\hyperref[thm_cut]{main theorem}}]
Appendix~\ref{sec_cut_proof} extends Corollary~\ref{cor_normalized} to arbitrary inputs and confidence $1-\delta$, proving Theorem~\ref{thm_reduction}.
With the solver of Theorem~\ref{thm_signed}, the calls cost $O(mL^3)$ times the sum in~\eqref{eq_calls} by~\eqref{eq_signed_work}.
Adding the work outside the calls gives~\eqref{eq_work} since $L\asymp\log(2m)$.
\end{proof}

\clearpage
\appendix
\section{The coincidence probability}\label{sec_coincidence}

Both algorithms in Section~\ref{sec_reduction} use the following facts about~\eqref{eq_s}.
We sum the weights of parallel edges and ignore the signs.

\begin{lemma}\label{lem_s}
For a normalized graph with $m'$ edges and coincidence probability $s'$,
\begin{equation}\label{eq_s_bounds}
 \left(\sum_i\sqrt{\pi_i}\right)^2\le 2m's',
 \qquad s'\ge1/\sqrt{2m'} .
\end{equation}
One can compute a dyadic number in $[s'/2,s']$ in $O(mL)$ word operations.

If two normalized graphs have directed weights $\tau_{ij}=\pi_i P_{ij}$ and $\widetilde\tau_{ij}=\widetilde \pi_i\widetilde P_{ij}$, their coincidence probabilities differ by at most $3\sum_{ij}|\tau_{ij}-\widetilde\tau_{ij}|$.
\end{lemma}

\begin{proof}
Let $d_i^{\,0}$ be the number of distinct neighbors of $i$.
Cauchy-Schwarz gives $\sum_j P_{ij}^2\ge 1/d_i^{\,0}$ and
\[
 \left(\sum_i\sqrt{\pi_i}\right)^2
 \le\left(\sum_i d_i^{\,0}\right)\sum_i \pi_i/d_i^{\,0}\le2m's'.
\]
For the lower bound use $\tau_{ij}=\tau_{ji}$, the arithmetic-geometric mean inequality and Cauchy-Schwarz to obtain
\[
 s'=\sum_{ij}\frac{\tau_{ij}^2}{\pi_i}
 \ge \sum_{ij}\frac{\tau_{ij}^2}{\sqrt{\pi_i\pi_j}}
 \ge \frac1{\sum_{ij:\tau_{ij}>0}\sqrt{\pi_i\pi_j}}
 \ge\frac1{\sqrt{2m'}} .
\]
Here $\sum_{ij}\pi_i\pi_j=1$.

To compute the dyadic approximation, first sort the edges by their endpoints and combine parallel edges.
This takes $O(mL)$ word operations.
For $p=\lceil\log_2(8(m')^2)\rceil$, round each nonzero summand $\tau_{ij}^2/\pi_i$ down to a multiple of $2^{-p}$ and add the results.
The integer edge weights and degrees before normalization have $O(L)$ bits, so each rounding takes a constant number of word operations by integer division.
There are at most $2m'$ summands.
By~\eqref{eq_s_bounds}, the total error is at most $2m'\cdot2^{-p}\le1/(4m')\le s'/2$.

For the last assertion sum the function $x\mapsto\sum_j x_j^2/\sum_j x_j$ over the rows of the directed weights, with value zero at a zero row.
All partial derivatives on the nonnegative orthant away from zero have absolute value at most three, and the function is continuous at zero.
\end{proof}

\section{The minimizer of the soft dual}\label{sec_homotopy_proof}

\begin{proof}[Proof of Lemma~\ref{lem_homotopy}]
On $x\ge\theta d$ the linear term $w^\top x$ tends to infinity with $\|x\|_2$ since every $w_i$ is positive.
Thus the minimum is attained.
To verify~\eqref{eq_gradient} and strict convexity, put $B=\theta C-\diag x$ and $U=\diag u$.
By differentiating the exponential series,
\[
 \left.\frac{\dd}{\dd s}e^{B+sU}\right|_{s=0}=\int_0^1 e^{tB}Ue^{(1-t)B}\,\dd t.
\]
Taking traces and using cyclicity gives~\eqref{eq_gradient}.
Differentiating again yields
\[
 u^\top\nabla^2\Psi_\theta(x)u=\int_0^1\F{e^{tB/2}U e^{(1-t)B/2}}^2\,\dd t .
\]
The integral is positive for $u\ne0$, so the minimum is unique.
On any compact interval of positive $\theta$, comparison with $z=\one$ bounds all minimizers in the fixed domain $z\ge d$.
For $\theta_j\to\theta>0$, every limit point of $x_{\theta_j}^*/\theta_j$ minimizes $\Psi_\theta(\theta z)/\theta$ by continuity of the objective.
By uniqueness the sequence converges to $x_\theta^*/\theta$.

The optimality conditions in~\eqref{eq_gradient} are $a_i\ge0$ and $a_i(x_i^*-\theta d_i)=0$.
Consequently $(X,a)$ is primal feasible and $\Tr X\le1$.
Thus $X\preceq I$ and $\log X=\theta C-\diag x^*\preceq0$, giving dual feasibility.
Using $\diag X+a=w$ and complementary slackness gives
\[
 \Psi_\theta^*-\theta(C\bullet X+d^\top a)=\Tr X-\Tr(X\log X).
\]
For $t=\Tr X\le1$ the right side is at most $t(1+\log(n/t))\le1+\log n$ by concavity applied to the eigenvalues.
This proves~\eqref{eq_exact_gap}.
\end{proof}

\section{Computing the matrix exponential products}\label{sec_products}

\subsection{Construction of the vertex weights}\label{sec_weights}

\begin{proof}[Proof of Lemma~\ref{lem_scale}]
Recall that $\pi_i$ is the normalized weighted degree and $\pi_i P_{ij}=\pi_j P_{ji}$.
Write $d_0=\sum_i\sqrt{\pi_i}$.
We construct the weights in the form
\begin{equation}\label{eq_weights_construction}
 w_i=\frac{\pi_i r_i}{Z},\qquad Z=\sum_j\pi_j r_j,
\end{equation}
where the $r_i$ are integer powers of two.
The lower bound in~\eqref{eq_walk_bounds} requires $r_i\ge\max\{1,1/(d_0\sqrt{\pi_i})\}$.
By reversibility, $(P^\top w)_i=\pi_i(Pr)_i/Z$, so the other bound is equivalent to $Pr\le10r$.

In $O(nL)$ operations, use bisection to find dyadic $q_i$ with $\sqrt{\pi_i/2}\le q_i\le\sqrt{\pi_i}$.
This takes $O(L)$ bits per coordinate since $\pi_i$ is at least inverse polynomial in $m$.
Let $t_i$ be the smallest power of two at least $\max\{1,1/(q_i\sum_j q_j)\}$.
Then
\[
 \max\{1,1/(d_0\sqrt{\pi_i})\}\le t_i\le 4\max\{1,1/(d_0\sqrt{\pi_i})\}.
\]
Start at $r^{(0)}=t$ and set $k_0=\lceil\log_2(\max_i t_i)\rceil=O(L)$.
For $k=0,\ldots,k_0-1$ compute
\[
 r^{(k+1)}=t+\left\lceil P r^{(k)}/2\right\rceil
\]
with coordinatewise ceilings.
Round each entry of $r^{(k_0)}$ up to the nearest power of two to obtain $r$.
All iterates are integers with $O(L)$ bits, and each step takes $O(m)$ operations using the integer edge weights and degrees.

Since $\pi^\top t\le4\sum_i(\pi_i+\sqrt{\pi_i}/d_0)=8$ and $\pi^\top P=\pi^\top$, we have
\[
 \pi^\top r^{(k+1)}\le9+\tfrac12\pi^\top r^{(k)} .
\]
Thus $\pi^\top r^{(k)}\le18$ and $1\le Z\le36$.
To bound $Pr$, let $b=\sum_{j=0}^{k_0}2^{-j}P^jt$ be the final iterate without ceilings.
Each ceiling adds less than one per coordinate, so $b\le r^{(k_0)}\le b+2\one$.
Since $P$ is stochastic and $2^{-k_0}\max_i t_i\le1$,
\[
 Pb=2(b-t)+2^{-k_0}P^{k_0+1}t\le2b+\one.
\]
It follows that $Pr^{(k_0)}\le 2r^{(k_0)}+3\one\le5r^{(k_0)}$.
Rounding up at most doubles each entry, giving $Pr\le10r$.
Together with $r\ge t$ this proves~\eqref{eq_walk_bounds}.

Equation~\eqref{eq_weights_construction} gives $\sum_i w_i=1$.
To prove the matrix bounds in~\eqref{eq_weight_bounds}, use~\eqref{eq_scale} to write, for any $u\in\R^n$,
\[
 0\le u^\top C u
 =\frac{1}{4Z}\sum_{e=ij\in E}c_e
 \left(\frac{u_i}{\sqrt{w_i}}+\sigma_e\frac{u_j}{\sqrt{w_j}}\right)^2
 \le\sum_i\frac{\pi_i}{Z w_i}u_i^2\le\|u\|_2^2 .
\]
For the entrywise bound, $\sum_{e\ni i}c_e=2\pi_i$ gives
\[
 (|C|\sqrt w)_i\le\frac{\pi_i}{2Z\sqrt{w_i}}
             +\frac{\sum_{e\ni i}c_e}{4Z\sqrt{w_i}}
          =\frac{\sqrt{w_i}}{r_i}\le\sqrt{w_i}.
\]
Finally $d_i=(1/2+\kappa)/r_i\in(0,1]$.
\end{proof}

If $\pi_i=b_i/B$ with integer weighted degrees $b_i$ and $B=\sum_i b_i$, then $Z w_i=b_i r_i/B$ and $w_i=b_i r_i/\sum_j b_j r_j$.
The integer edge sums, degrees and $r_i$ thus specify $Z,w,C,d$ exactly with $O(L)$ bits per stored number.
In particular $d_i$ is dyadic.
We evaluate the nonzero entries of $C$ only to the precision required for each product.

\subsection{Estimates for the linear systems}

To analyze the linear systems, let $r_i=Z w_i/\pi_i$, $R=\diag(r_i)$ and $d_0=\sum_i\sqrt{\pi_i}$.
Define the signed and unsigned normalized adjacency matrices by
\begin{equation}\label{eq_adj}
 H^\sigma_{ij}=\frac{\sum_{e=ij}\sigma_e c_e}{2\sqrt{\pi_i\pi_j}},
 \qquad H^0_{ij}=\frac{\sum_{e=ij}c_e}{2\sqrt{\pi_i\pi_j}}
               =\sqrt{\frac{\pi_i}{\pi_j}}P_{ij}.
\end{equation}
Both matrices have operator norm at most one since $H^0$ is symmetric and similar to $P$, and $|H^\sigma|\le H^0$ entrywise.
By~\eqref{eq_scale},
\[
 C=\tfrac12R^{-1/2}(I+H^\sigma)R^{-1/2},\qquad
 d_i-C_{ii}=\kappa/r_i .
\]

\begin{lemma}\label{lem_weight_estimates}
For the weights in Lemma~\ref{lem_scale} we have
\begin{equation}\label{eq_scaling}
 \op{R^{1/2} H^0 R^{-1/2}}\le\sqrt{10},\qquad
 \sum_i\frac1{r_i}\le d_0^2,\qquad
 \sum_{ij}\frac{(H^0_{ij})^2}{r_i r_j}\le d_0^2 s'.
\end{equation}
\end{lemma}

\begin{proof}
For any $u\in\R^n$, Jensen's inequality and $P^\top w\le10w$ give
\[
 \|R^{1/2}H^0R^{-1/2}u\|_2^2
 =\sum_i w_i\left(\sum_j P_{ij}\frac{u_j}{\sqrt{w_j}}\right)^2
 \le\sum_j\frac{(P^\top w)_j}{w_j}u_j^2
 \le10\|u\|_2^2 .
\]
The lower bound on $w_i$ in~\eqref{eq_walk_bounds} gives $1/r_i\le d_0\sqrt{\pi_i}$.
Summing gives the second inequality in~\eqref{eq_scaling}.
For the last one, use $\tau_{ij}=\pi_i P_{ij}=\pi_j P_{ji}$ to obtain
\[
 \sum_{ij}\frac{(H^0_{ij})^2}{r_i r_j}
 \le d_0^2\sum_{ij}\frac{\tau_{ij}^2}{\sqrt{\pi_i\pi_j}}
 \le d_0^2\sum_{ij}\frac{\tau_{ij}^2}{\pi_i}=d_0^2 s'.
\]
The second inequality uses the arithmetic-geometric mean inequality and symmetry.
\end{proof}

\subsection{Scaling the linear system}

Fix $A=A(x,D)$ satisfying~\eqref{eq_spectrum}.
Use the dyadic $h\in[s'/2,s']$ from Section~\ref{sec_approx}.
We first prove the bound on the cost of applying $(F+hI)^{-1}$ in~\eqref{eq_cayley}.
The matrix $F$ in~\eqref{eq_transform} satisfies
\begin{equation}\label{eq_system}
 K^{-1}I\preceq F\preceq C_8 I,\qquad
 F_{ii}\ge \frac{\kappa}{2r_i D_i},\qquad
 F-\diag(\diag F)=-\tfrac14 (R D)^{-1/2}H^\sigma(R D)^{-1/2} .
\end{equation}
The first bound follows from~\eqref{eq_spectrum}, the second from $x_i-\theta C_{ii}\ge\theta(d_i-C_{ii})=\theta\kappa/r_i$ and the third from~\eqref{eq_scale} and~\eqref{eq_adj}.
Scale $F+hI$ so that its diagonal is $hI+R^{-1}$.
In this section $B$ denotes the resulting system matrix.
Put
\begin{equation}\label{eq_system_scale}
 G=\diag(\diag(F+hI)),\qquad W=hI+R^{-1},\qquad
 E=(WG^{-1})^{1/2},\qquad B=E(F+hI)E .
\end{equation}

\begin{lemma}\label{lem_system}
For absolute constants $c_9,C_9'>0$ we have $c_9 hI\preceq B\preceq C_9'I$.
\end{lemma}

\begin{proof}
Put $N=F+hI-G$.
By~\eqref{eq_system}, $\op{H^\sigma}\le1$ and $G\succeq(\kappa/2)(RD)^{-1}$ give $F+hI\preceq C'G$.
This proves the upper bound since $EGE=W\preceq2I$.
For any vector $u$,
\begin{align*}
 \|E^{-1}u\|_2^2
 &=\|(WG)^{-1/2}(F+hI-N)u\|_2^2\\
 &\le (2/h)\|G^{-1/2}(F+hI)u\|_2^2+2\|(WG)^{-1/2}N u\|_2^2\\
 &\lesssim h^{-1}u^\top(F+hI)u+\|u\|_2^2 .
\end{align*}
For the first term use $(F+hI)G^{-1}(F+hI)\preceq C'(F+hI)$.
For the second, the absolute entries of $(WG)^{-1/2}N$ are dominated by a constant times those of $R^{1/2}H^0R^{-1/2}$, since $W\succeq R^{-1}$, $G\succeq(\kappa/2)(RD)^{-1}$ and $D\succeq I$.
Apply Lemma~\ref{lem_weight_estimates}.
The lower bound now follows from $F+hI\succeq h I$ by substituting $u=Ev$.
\end{proof}

\subsection{Sampling entries, including the diagonal}

We want to replace multiplication by $B$ by a sum of a few single-entry products.
The error is measured using $\|v\|_{B^{-1}}^2=v^\top B^{-1}v$.
A uniform estimate on $\op{B^{-1}}$ would lose too much when $h$ is small.
Instead we bound each diagonal entry of $B^{-1}$ separately.

\begin{lemma}\label{lem_table}
In $O(mL)$ work one can construct an array of $O(m)$ slots, each specifying a matrix with at most one nonzero entry.
For $T'$ drawn uniformly from the array and every vector $x$,
\begin{equation}\label{eq_vr}
 \E T'=B,\qquad \E\|T'x\|_{B^{-1}}^2\lesssim mh\|x\|_2^2 .
\end{equation}
The array size is a power of two.
The identities refer to the exact entries specified by the sampled indices and their probabilities.
\end{lemma}

\begin{proof}
Let $B^0$ denote the entrywise absolute value of $B$.
Its off-diagonal entries satisfy
\[
 B^0_{ij}\lesssim H^0_{ij}/\sqrt{r_i r_j},
\]
because $G_{ii} r_i D_i\gtrsim 1+h r_i$.
Define
\[
 q_i=\sum_j (H^0_{ij})^2/r_j,\qquad
 b_i=W_{ii}^{-1}(1+q_i/h).
\]
The identity $W_{ii}e_i=B e_i-(B-W)e_i$ gives
\[
 (B^{-1})_{ii}\le2/W_{ii}+
       \frac{2\|(B-W)e_i\|_2^2}{c_9 h W_{ii}^2}
 \lesssim b_i ,
\]
using $\|(B-W)e_i\|_2^2\lesssim q_i/r_i$.
Let $t=B^0\sqrt b$ and $U_0=\sum_j t_j^2$.
The diagonal contributes at most a constant times $\sum_i W_{ii}(1+q_i/h)$ to $U_0$.
This is $O(mh)$ since
\[
 \sum_i q_i\le\sum_i1/r_i\le d_0^2,\qquad
 nh+d_0^2+d_0^2 s'/h=O(mh)
\]
by $\op{H^0}\le1$, $\sum_i q_i/r_i\le d_0^2 s'$ from~\eqref{eq_scaling}, and $d_0^2\le 2m's'=O(mh)$ from Lemma~\ref{lem_s}.
For the off-diagonal part,
\[
 \|(B^0-W)\sqrt b\|_2^2
 \lesssim\|R^{-1/2}H^0R^{1/2}\|_{\rm op}^2
       \sum_i b_i/r_i^2
 \lesssim\sum_i(1+q_i/h)/r_i=O(mh).
\]
The operator is the transpose of the one in~\eqref{eq_scaling}.

For each nonzero matrix position $(i,j)$ put $p_{ij}=B^0_{ij}\sqrt{b_i} t_j/U_0$.
These numbers sum to one.
Use probabilities $\widehat p_{ij}\ge p_{ij}/8$ and return $B_{ij}e_i e_j^\top/\widehat p_{ij}$ for this outcome, returning zero for leftover probability.
The first equality in~\eqref{eq_vr} is immediate, and
\[
 \E\|T'x\|_{B^{-1}}^2
 \lesssim \sum_{ij:B_{ij}\ne0}\frac{B_{ij}^2 b_i}{\widehat p_{ij}}x_j^2
 \lesssim U_0\sum_j\frac{x_j^2}{t_j}\sum_i B^0_{ij}\sqrt{b_i}
 = U_0\|x\|_2^2 .
\]

Take a power of two $N_{\rm tab}$ between the number of nonzero entries and twice that number.
Compute $\tilde p_{ij}\in[p_{ij}/2,2p_{ij}]$ and give position $(i,j)$ exactly $\lceil N_{\rm tab}\tilde p_{ij}\rceil$ slots in an array of $4N_{\rm tab}$ slots.
Fill the unused slots with zeros.
All probabilities in the estimator are the actual slot counts divided by $4N_{\rm tab}$.
The nonzero positions are known by combining repeated signed edges using their common denominator.
The off-diagonal entries are scaled sums of signed integer weights with a common denominator. All nonzero input weights, entries and probabilities are between $2^{-O(L)}$ and $2^{O(L)}$.
Computing their approximations uses $O(L)$ work per entry by Appendix~\ref{sec_finite}.
\end{proof}

\subsection{The shifted inverse}

We use variance reduction~\cite{svrg,garber}.
Let $\widehat B$ be the average of $N_1=\lceil C'mh\rceil$ pairwise independent samples from Lemma~\ref{lem_table}, where $C'$ is sufficiently large.
By pairwise independence and~\eqref{eq_vr},
\begin{equation}\label{eq_average_B}
 \E\widehat B=B,\qquad
 \E\|(\widehat B-B)x\|_{B^{-1}}^2\le\|x\|_2^2 .
\end{equation}
To solve $B x=b$ start at zero and add approximate solutions of residual systems using the following algorithm.
The integer $N_2$ is the smallest power of two at least $16/(\gamma c_9 h)$ for a fixed dyadic $0<\gamma\le\min\{1/16,1/(C_9'+2)\}$.

\begin{algorithm}[H]
\caption{One correction for a residual $z=b-Bx$}\label{alg_correction}
\begin{algorithmic}[1]
\State Choose $j$ uniformly from $\{0,\dots,N_2-1\}$, \quad $d\gets0$
\For{$k=0,\dots,j-1$}
  \State Draw a fresh $\widehat B_k$ using the array of Lemma~\ref{lem_table}
  \State $d\gets d-\gamma\widehat B_k(d+k\gamma z)$
\EndFor
\State \Return $d+j\gamma z$
\end{algorithmic}
\end{algorithm}

Only the entries of $d+k\gamma z$ named by a sampled column are needed, and only the sampled rows of $d$ change.
Thus the loop does not form an $n$-vector at each $k$.

\begin{lemma}\label{lem_shift}
For any fixed $c>0$, a product by $(F+hI)^{-1}$ on an input of norm $2^{O(L)}$ can be computed to Euclidean error at most $2^{-cL}$ with failure probability at most $2^{-cL}$ in $O(mL)$ word operations.
\end{lemma}

\begin{proof}
Use Algorithm~\ref{alg_correction} first in exact arithmetic.
For $z=By$ write $v_k=d+k\gamma z$ at the start of step $k$.
Then $v_0=0$ and $v_{k+1}=v_k+\gamma(z-\widehat B_k v_k)$.
Writing $e_k=v_k-y$, the conditional second moment satisfies
\begin{align*}
 \E_k\|e_{k+1}\|_{B^{-1}}^2
 &\le\|e_k\|_{B^{-1}}^2-2\gamma\|e_k\|_2^2
    +\gamma^2(C_9'\|e_k\|_2^2+\|v_k\|_2^2)\\
 &\le\|e_k\|_{B^{-1}}^2-\gamma\|e_k\|_2^2+2\gamma^2\|y\|_2^2 .
\end{align*}
Here the first inequality uses~\eqref{eq_average_B} and Lemma~\ref{lem_system}, and the second uses $\|v_k\|_2^2\le2\|e_k\|_2^2+2\|y\|_2^2$ with $\gamma(C_9'+2)\le1$.
Imagine drawing all $N_2$ updates independently of $j$.
Summing gives $\E\|e_j\|_2^2\le(1/(\gamma c_9 hN_2)+2\gamma)\|y\|_2^2\le\|y\|_2^2/4$.
Consequently adding this correction contracts the expected squared error by a factor at most $1/4$.
After $O(L)$ independent corrections, Markov's inequality gives the desired accuracy and probability, also after the multiplications by $E$ in $(F+hI)^{-1}=E B^{-1}E$.

Each correction uses $O(m+N_2N_1)=O(m)$ operations including forming the full residual $z$.
All the samples for one step read the same old $d$.
The increments for repeated rows can be accumulated in a list of updates and applied after all the reads.

To count random bits, let $2^b$ be the array size and $a=\lceil\log_2 N_1\rceil$.
Take two fresh independent uniform $(a+b)$-bit integers $A_0,B_0'$ per inner step.
Use the top $b$ bits of
\[
 (A_0 i+B_0')\bmod 2^{a+b},\qquad 0\le i<N_1 ,
\]
as the slot indices.
This is the multiply-shift construction~\cite[Theorem 3.5]{thorup}.
To see pairwise independence, condition on the entire residue for $i$.
The integer $A_0$ is still uniform because $B_0'$ was independent and uniform.
For $i'\ne i$ the difference of the residues modulo $2^{a+b}$ is uniform on the multiples of the largest power of two dividing $i'-i$.
That power is at most $2^a$, so every interval specified by the top $b$ bits has the same conditional probability.
The bit cost per correction is $O(N_2L)=O(m)$, since $1/h=O(\sqrt m)$ by Lemma~\ref{lem_s} and $L=O(\sqrt m)$.
The preparation of the array and residual matrix costs $O(mL)$ once.
Lemma~\ref{lem_stability} in Appendix~\ref{sec_finite} verifies that all these computations use a constant number of words per scalar.
\end{proof}

\subsection{One Chebyshev expansion}

We use a repeated real pole for the exponential as in~\cite{ssv,osv} and the Chebyshev expansion of the resulting function on $[-1,1]$~\cite{trefethen,sachdeva-vishnoi}.
For an application with many different prices it is useful that the coefficients below are bounded and depend only on the scale and the shift.

\begin{lemma}\label{lem_single}
Let $L\ge 2$ be an integer and $L\le p\le2^{O(L)}$.
For any fixed $c>0$ there is a polynomial $Q$ of degree $D_*=O(\sqrt{pL})$ with Chebyshev coefficients of absolute value at most two such that
\begin{equation}\label{eq_single}
 \sup_{x\ge0}\left|e^{-x}-Q\left(\frac{p-x}{p+x}\right)\right|\le 2^{-cL}.
\end{equation}
For $p$ given to sufficiently high $O(L)$-bit precision the coefficients can be computed to the same accuracy in $O(D_*^2+D_*L)$ word operations.
\end{lemma}

\begin{proof}
Consider the even periodic function
\[
 f(t)=\exp\big(-p\tan^2(t/2)\big)
\]
with value zero at odd multiples of $\pi$.
We prove $\|f^{(L)}\|_\infty\le(C\sqrt{pL})^L$.
By symmetry assume $0\le t<\pi$.
If $t\le\pi/2$, on the complex circle about $t$ of radius $r=\sqrt{L/p}/16$ we have $|\Im\tan(z/2)|\le C r$.
Indeed
\[
 \tan((x+iy)/2)=\frac{\sin x+i\sinh y}{\cos x+\cosh y}.
\]
It follows that $|f(z)|\le e^{C p r^2}$, so Cauchy's derivative estimate gives the claim.

For $t>\pi/2$ use radius $d/32$ with $d=\pi-t$.
On and inside this circle $\sin x\ge d/2$, $|\sinh y|\le d/16$ and $0<\cos x+\cosh y\le 2d^2$.
Thus $\Re(\tan^2(z/2))\ge c_0/d^2$ for an absolute $c_0>0$.
Cauchy's estimate gives
\[
 |f^{(L)}(t)|\le L!(32/d)^L e^{-c_0 p/d^2}\le(C\sqrt{pL})^L .
\]
For the last inequality maximize $d^{-L}e^{-c_0p/d^2}$.
The same argument for each derivative shows that all derivatives vanish at the endpoints.

Integration by parts $L$ times now bounds the absolute Fourier coefficient at $j\ne0$ by $(C\sqrt{pL}/|j|)^L$.
The sum of the discarded absolute coefficients is at most $2D_*(C\sqrt{pL}/D_*)^L/(L-1)$ by integral comparison. Taking $D_*$ a sufficiently large integer multiple of $\lceil\sqrt{pL}\rceil$ makes this at most $2^{-cL}/4$ since $p\le2^{O(L)}$.
Interpolate at $t_j=2\pi j/(2D_*+1)$ for $0\le j\le2D_*$.
Each discarded frequency agrees on the grid with a retained frequency, so the error is at most twice this tail.
Writing the cosines as $T_j(\cos t)$ gives $Q$ since $\cos t=(p-x)/(p+x)$ for $x=p\tan^2(t/2)$.
The discrete cosine coefficients have absolute value at most two.

Precompute the $2D_*+1$ cosines and function values once using $p(1-\cos t)/(1+\cos t)$ for the exponent magnitude.
The denominator is at least a constant times $(2D_*+1)^{-2}$.
Use zero if the magnitude exceeds a sufficiently large fixed multiple of $L$.
All local errors are amplified by at most $2^{O(L)}$.
The scalar computations of Appendix~\ref{sec_finite} cost $O(L)$ per angle, and the coefficient sums cost $O(D_*^2)$ operations by indexing the stored cosines.
Use a sufficiently fine mesh of $O(L)$ bits for the required tolerances.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm_products}]
Let $\mathcal Z=(2p/\theta)(F+hI)^{-1}-I$.
By~\eqref{eq_cayley} and Lemma~\ref{lem_single}, $e^L D^{-1/2} Q(\mathcal Z)b$ approximates the desired product.
Use a sufficiently large constant in the degree to cover the final factor $e^L\|b\|_2$.
The degree is $D_*=O(L\sqrt{1+Kh})$, so the coefficients cost $O(KL^2)$ operations once per scale and signed graph.

Write $Q(z)=\sum_{j=0}^{D_*}a_j T_j(z)$ in Chebyshev polynomials of the first kind.
Compute $v_0=b$, $v_1=\mathcal Z b$ and $v_{j+1}=2\mathcal Z v_j-v_{j-1}$, accumulating $\sum_j a_j v_j$.
Each step uses one product from Lemma~\ref{lem_shift}.
Since the spectrum of $\mathcal Z$ is in $[-1,1]$, $\|T_j(\mathcal Z)b\|_2\le\|b\|_2$.
An additive error in the recurrence after $l$ further steps is multiplied by the Chebyshev polynomial of the second kind $U_l(\mathcal Z)$, of operator norm at most $l+1$ by $|\sin((l+1)t)|\le(l+1)|\sin t|$.
Thus the total amplification of all local errors is at most $2^{O(L)}$, including coefficient errors and the final scaling.
Taking sufficiently large fixed multiples of $L$ bits for the local accuracies keeps each computed vector within Euclidean distance one of its exact counterpart and achieves error $2^{-cL}$ at the output.
Set the conditional failure bounds in Lemma~\ref{lem_shift} small enough for a union bound over $D_*$ calls.
The cost is $O(m L D_*)$, proving~\eqref{eq_product} since $h\asymp s'$.
\end{proof}

\section{Analysis of the corrector}\label{sec_contraction}

We prove Lemma~\ref{lem_correct}.
We call the $T$ iterations of Algorithm~\ref{alg_step} a block.
The estimates for a block apply to $x_{\rm out}$ and the rows $v_i^{\rm out}$ in~\eqref{eq_vectors}, before preparing the price and rounding the rows.
We first show how these estimates imply the lemma.

\subsection{Choice of parameters in Algorithm~\ref{alg_step}}\label{sec_parameters}

Fix a sufficiently large absolute power of two $M$ and a sufficiently small positive dyadic constant $c_v$.
Let $V$ be the largest power of two at most $\max\{1,c_v \ell_K\}/M$.
Thus $V\asymp \ell_K$ and $1\le MV\le\ell_K\le\min\{K,L\}$.
By~\eqref{eq_speed}, $T$ is an integer power of two and $L\le T$.
If $MV>1$ then $M^2L\eta\le c_v^2 \ell_K^2/K=O(c_v^2)$.
This will make the cost of changing $D$ small.

The threshold $S_0$ and the number $q$ of levels are powers of two.
Take $S_0$ to be the smallest such power at least $\eta^{-5/8}$ and $q$ the largest such power at most $\log_2(1/\eta)/16$.
For $s_0\ge0$ define
\begin{equation}\label{eq_atten}
 j(s_0)=\min\big(\{q\}\cup\{r\in\{0,\ldots,q\}:s_0\le 2^r S_0\}\big),
 \qquad \chi(s_0)=1-j(s_0)/q .
\end{equation}
Then $\chi$ equals one through $S_0$ and decreases by $1/q$ on successive dyadic intervals until it is zero.
The parameters satisfy
\begin{equation}\label{eq_level_bounds}
 S_0^2\ge MV/\eta,\qquad 2^q S_0\le\eta^{-3/4},\qquad
 q\asymp\log(2\theta),\qquad V=O(q).
\end{equation}
Indeed $V=O(1+\log K)$, $\eta=V^2/\theta$ and $MV\le\eta^{-1/4}$ for sufficiently large $L$, uniformly in $K$.
Also $2^q S_0\le2\eta^{-11/16}\le\eta^{-3/4}$.
All parameters can be chosen by integer comparisons on powers of two.

\subsection{Preparing the price for the next call}

For any $y\ge d$ define $\operatorname{Cap}(y)$ by the operation in the next lemma.

\begin{lemma}\label{lem_cap}
Let $I=\{i:y_i>4\}$.
Set $\operatorname{Cap}(y)_i=2$ for $i\in I$ and define the other entries by
\begin{equation}\label{eq_cap}
 \operatorname{Cap}(y)_j=y_j+\sum_{i\in I}|C_{ij}|\sqrt{w_i/w_j}\qquad(j\notin I).
\end{equation}
For a feasible price $y$, this gives a feasible price in $[0,5]^n$ of no larger objective value.
\end{lemma}

\begin{proof}
The additions are at most one by $|C|\sqrt w\le\sqrt w$, and their total cost is at most $\sum_{i\in I}w_i$ by symmetry and the same inequality.
The decrease on $I$ is at least twice that amount.
The price lower bounds are preserved since $d_i\le1$.
On $I$ the new slack $2I_{|I|}-C_{II}$ dominates the identity, and on the complement the old slack is positive semidefinite.
For a test vector $u$, bound each cross term by
\[
 2|C_{ij}u_i u_j|\le |C_{ij}|
 \left(\sqrt{w_j/w_i}\,u_i^2+\sqrt{w_i/w_j}\,u_j^2\right).
\]
The coefficient sums on $I$ are at most one, and on the complement they are exactly the additions in~\eqref{eq_cap}.
This proves feasibility.
By~\eqref{eq_scale}, $|C_{ij}|\sqrt{w_i/w_j}=|\sum_{e=ij}\sigma_e c_e|/(4Z w_j)$ for $i\ne j$.
Thus the cap uses rational operations with a common denominator at each vertex.
\end{proof}

Write $\lceil y\rceil_\Delta$ for coordinatewise rounding up to multiples of $\Delta$.

\begin{lemma}\label{lem_prepare}
For $z\ge\theta d$ set
\begin{equation}\label{eq_prepare}
 x'=\operatorname{Prepare}_\theta(z)
   =L\one+\theta\left\lceil\operatorname{Cap}(z/\theta)\right\rceil_{1/(8K)}.
\end{equation}
Then $\theta d+L\one\le x'\le(6\theta+L)\one$.
If $z/\theta$ is feasible, $x'$ is admissible at $\theta$ and
\begin{equation}\label{eq_prepare_value}
 w^\top(x'-L\one)\le w^\top z+L/8 .
\end{equation}
\end{lemma}

\begin{proof}
The coordinate bounds for $\operatorname{Cap}$ in Lemma~\ref{lem_cap} use only $z/\theta\ge d$.
Rounding up preserves feasibility when $z/\theta$ is feasible and increases the objective by at most $1/(8K)$ before scaling by $\theta=KL$.
Now apply~\eqref{eq_start}.
\end{proof}

\subsection{The estimates before preparing the price}

Write $B_0=w^\top x_0-\theta\omega$.
A scaled price $x$ is feasible if $x/\theta$ is feasible.

\begin{lemma}\label{lem_contraction}
Under the assumptions of Lemma~\ref{lem_correct}, there are absolute constants $0<\rho_1<1$ and $C_1>0$ with the following property.
On an event $\mathcal G_1$ of probability at least $1-2^{-L/4}$, the scaled price $x_{\rm out}$ in Algorithm~\ref{alg_step} is feasible and the vectors $v^{\rm out}_i$ have norm at most one.
The errors satisfy
\begin{align}
 \E[\one_{\mathcal G_1}(w^\top x_{\rm out}-\theta\omega)]
   &\le\rho_1 B_0+C_1 L,\label{eq_block_dual}\\
 \E[\one_{\mathcal G_1}\theta(\omega-J(v^{\rm out})/Z)]
   &\le C_1(B_0+L).\label{eq_block_primal}
\end{align}
The dimension is $O(KL/\ell_K)$, and the work on every run is $O(mK L^3(1+\sqrt{Ks'})/\ell_K)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem_correct} assuming Lemma~\ref{lem_contraction}]
Use~\eqref{eq_prepare} with $z=x_{\rm out}$ and the row rounding of Appendix~\ref{sec_finite}.
In case of overflow return $(\theta+L)\one$ and zero rows.
All coordinate and norm bounds hold on every run.
The price uses a fixed dyadic mesh since $\theta/(8K)=L/8$.
The work of the last two operations is $O(m+n(L+T))$ and fits the bound of the lemma.

Lemma~\ref{lem_prepare} gives $\mathcal G_1\subseteq\mathcal G$, which proves~\eqref{eq_admissible_out}.
On $\mathcal G_1$, by~\eqref{eq_approx_price} and~\eqref{eq_prepare_value},
\[
 \mathcal E_\theta(x')\le w^\top x_{\rm out}-\theta\omega+9L/8+ne^{-L}.
\]
On $\mathcal G\setminus\mathcal G_1$, admissibility gives $\mathcal E_\theta(x')=O(\theta)$.
Moreover $B_0\le \mathcal E_\theta(x_0)+L$ by~\eqref{eq_approx_price}.
Substitution in~\eqref{eq_block_dual} proves~\eqref{eq_correct_dual} with $\rho=\rho_1$, since $\theta 2^{-L/4}\le1$.

For the primal estimate, rounding on $\mathcal G_1$ changes the value by at most $2^{-L}$.
On $\mathcal G_1^c$ the scaled primal gap is at most $\theta\omega\le\theta$ since the returned rows have norms at most one and $J(v)\ge0$.
Using~\eqref{eq_block_primal} and the same bound on $B_0$ proves~\eqref{eq_correct_primal}.
\end{proof}

We prove Lemma~\ref{lem_contraction} first with exact operations.
Appendix~\ref{sec_update_precision} gives the estimates for the rounded computation.

\subsection{Expected change of the price potential}\label{sec_drift}

Put $A_t=A(x_t,D_t)$ and $\widetilde A_t=A(\widetilde x_t,D_t)$.
Define
\begin{equation}\label{eq_phi}
 \phi(a)=\max_{|u|\le V}\left(ua-\frac{u^2}{2\eta}\right),\qquad
 \cL(p)=\sum_i w_i\phi(p_i),\qquad
 \Phi_t=\Psi_{\theta,D_t}(x_t)-\theta\omega+\cL(p_t).
\end{equation}
The derivative $\phi'(a)=[\eta a]_{[-V,V]}$ is $\eta$-Lipschitz.
In particular $u_{ti}=\phi'(\lambda p_{ti})$.
Write $r_t^{\rm del}=p^\circ-p_{t+1}$ for the entries removed by resets and set
\begin{equation}\label{eq_costs}
 \begin{split}
 R_t&=\cL(p^\circ)-\cL(p_{t+1})=\cL(r_t^{\rm del}),\qquad
 U_t=\sum_{i:s_{ti}>S_0}D_{ti}w_i s_{ti},\\
 \mathcal B_j&=\sum_{t<j}\left(\cL(p_t)/T+R_t+U_t+w^\top z_t\right),
 \qquad \mathcal A_j=\cL(p_j)+\mathcal B_j .
 \end{split}
\end{equation}
These quantities are used only in the proof.

\begin{lemma}\label{lem_scale_change}
At every step $1\le D_{ti}\le MV$, $M|u_{ti}|\le D_{ti}$ and $D_{t+1}\succeq D_t$.
For any $j\le T$,
\begin{equation}\label{eq_scale_change}
 w^\top(D_{t+1}-D_t)\one\le4M^2\eta R_t,\qquad
 \cL\left(\sum_{t<j}r_t^{\rm del}\right)\le4\sum_{t<j}R_t .
\end{equation}
\end{lemma}

\begin{proof}
The velocity bound follows by clipping if $D_{ti}=MV$ and by the reset rule otherwise.
On a reset let $a=p_i^\circ$.
We have $|a|>1/(M\eta)$.
Substitute $u=\sgn(a)/M$ in~\eqref{eq_phi} to get $\phi(a)\ge |a|/(2M)$.
The increase in $D_{ti}$ is at most $2M\eta |a|\le4M^2\eta\phi(a)$.
This proves the first inequality.
Successive nonzero $|r_{ti}^{\rm del}|$ at the same vertex more than double, since reaching $D_{ti}=MV$ precludes further resets.
Their sum is thus at most twice the last one.
Use monotonicity of $\phi$ on $[0,\infty)$, evenness and $\phi(2a)\le4\phi(a)$ for the second bound.
\end{proof}

The correction $z_{ti}$ is a clipped quadratic in the sampled square.
It compensates for two errors in the estimate of the change in $\Phi_t$.
The quadratic remainder in $\phi$ can be large, and reducing the large entries of $a_t$ can bias the estimate in~\eqref{eq_diagonal}.
We bound these errors first at one vertex.

\begin{lemma}\label{lem_scalar}
Condition on the state before drawing $b_t$.
Fix $i$ and use the local notation
\[
 D=D_{ti},\quad s_0=s_{ti},\quad
 h=\frac{(e^{-\widetilde A_t})_{ii}}{D w_i},\quad
 z=z_{ti},\quad R_*=\tfrac{\eta}{2}(\bar s_{ti}-1)^2 .
\]
For an absolute $c_0>0$ we have
\begin{equation}\label{eq_scalar}
 \E_t\big[R_*+(1/M+c_0)D s_0\one_{\{s_0>S_0\}}+(1+c_0-h/2)z\big]\lesssim\eta ,
\end{equation}
where $\E_t$ denotes this conditional expectation.
\end{lemma}

\begin{proof}
Expanding the second, fourth and sixth moments of a signed sum gives
\[
 \E_t s_0=h,\qquad \E_t s_0^2\le3h^2,\qquad \E_t s_0^3\le15h^3.
\]
Indeed only even multiplicities remain, and summing over pairings counts each such monomial at least once.
Cauchy-Schwarz gives $\Pr_t(s_0\ge h/2)\ge1/12$ for $h>0$.
Consequently
\begin{equation}\label{eq_scalar_bounds}
 \frac1{192}\min\{D,\eta h^2\}\le\E_t z\le3\eta h^2/4,\qquad
 D\E_t[s_0\one_{\{s_0>S_0\}}]\le15h\min\{D,\eta h^2\}.
\end{equation}
For the second inequality use the two bounds $Dh$ and $15D h^3/S_0^2$ and then~\eqref{eq_level_bounds}.

Since $0\le\bar s_{ti}\le\max(1,s_0)$ and $\bar s_{ti}\le\eta^{-3/4}$, we have
\[
 \E_t R_*\le\eta(1+3h^2),\qquad
 \E_t R_*\le 2\eta^{1/4}(1+h).
\]
For $h$ below a sufficiently large absolute constant the first bound and~\eqref{eq_scalar_bounds} prove~\eqref{eq_scalar}.
Above that constant $(h/2-1-c_0)\E_t z$ is at least $h\min\{D,\eta h^2\}/768$.
Choose $M$ large and $c_0$ small so that the tail term uses at most half of this amount.
If $\eta h^2\le D$, the first bound on $\E_t R_*$ fits in the remaining half by increasing the constant threshold for $h$.
If $\eta h^2>D$, use the second bound, $D\ge1$ and the uniform smallness of $\eta$ for large $L$.
\end{proof}

\begin{lemma}\label{lem_drift}
There are absolute constants $c_1'>0$ and $C_4$ such that
\begin{equation}\label{eq_drift}
 \E_t[\Phi_{t+1}+c_1'(\mathcal B_{t+1}-\mathcal B_t)]
 \le\Phi_t+C_4\eta .
\end{equation}
\end{lemma}

\begin{proof}
Put $u'_t=\widetilde x_t-x_t$ and $\nu_i=(e^{-\widetilde A_t})_{ii}/D_{ti}$.
Convexity of the trace exponential follows from the second derivative formula in Appendix~\ref{sec_homotopy_proof}, which applies to every symmetric direction $U$.
Using the gradient at the predicted price gives
$\Tr e^{-\widetilde A_t}-\Tr e^{-A_t}\le-\nu^\top u'_t$.
For $A'=\widetilde A_t+\diag(D_t^{-1}z_t)$, Golden-Thompson~\cite{golden,thompson} gives
\begin{equation}\label{eq_z}
 \Tr e^{-A'}\le\Tr\big(e^{-\widetilde A_t}e^{-\diag(D_t^{-1}z_t)}\big)
        \le \Tr e^{-\widetilde A_t}-\nu^\top z_t/2 ,
\end{equation}
since $0\le z_{ti}/D_{ti}\le1/4$.

The change of $D$ gives $A_{t+1}=N A' N+L(I-N^2)$ with $N=(D_t D_{t+1}^{-1})^{1/2}$.
For a unit eigenvector $v$ of $A_{t+1}$ use scalar Jensen in an eigenbasis of $A'$ with the squared coefficients of $Nv$ and the remaining weight $1-\|Nv\|_2^2$ on $L$.
This bounds $e^{-v^\top A_{t+1}v}$ by $v^\top N e^{-A'}N v+e^{-L}(1-\|Nv\|_2^2)$.
Sum over an orthonormal eigenbasis and use $N^2\preceq I$ to get $\Tr e^{-A_{t+1}}\le \Tr e^{-A'}+ne^{-L}$.
The linear price increase from the same change is at most $4M^2L\eta R_t$ by Lemma~\ref{lem_scale_change}.
This is at most $R_t/4$ by the choice of $c_v$ if $MV>1$, and vanishes otherwise.

By convexity $\cL(\lambda p_t)\le(1-1/T)\cL(p_t)$.
The subsequent change in coordinate $i$ before a reset is bounded by
\[
 \phi(p_i^\circ)-\phi(\lambda p_{ti})\le u_{ti}(\bar s_{ti}-1)+R_* .
\]
With $s_*=f_{ti}^2/w_i$ we have
\begin{equation}\label{eq_floor}
 u_{ti}(\bar s_{ti}-1)
 \le u'_{ti}(s_*-1)
 \le u'_{ti}(s_{ti}-1)+(D_{ti}/M)s_{ti}\one_{\{s_{ti}>S_0\}} .
\end{equation}
For the first inequality, at the price lower bound $u_{ti}\le u'_{ti}\le0$ and $\bar s_{ti}=\max(s_*,1)$.
Away from it there is equality.
The second inequality uses $|u'_{ti}|\le D_{ti}/M$ and $\chi(s_{ti})=1$ below the threshold.
In expectation the first term on the right, summed with weights $w_i$, is $(\nu-w)^\top u'_t$.
This cancels the bound on the contribution of the prediction to the price and trace.
Apply Lemma~\ref{lem_scalar} to the remaining terms, including~\eqref{eq_z}.
Resetting reduces $\cL$ by $R_t$, and $ne^{-L}\le\eta$.
This proves~\eqref{eq_drift} with $c_1'\le\min\{c_0,1/2\}$.
\end{proof}

\subsection{Using the same samples for the primal vectors}\label{sec_primal}

The dual objective in~\eqref{eq_dual} is linear in the prices.
To compare its average with the value of~\eqref{eq_vectors}, we must account for two changes to the samples.
First we reduce the entries above $S_0$ by~\eqref{eq_atten}.
Then we normalize each row using all the steps in the block.
The first change is controlled by $U_t$.
For the second we need bounds on partial sums of the squared entries.

\subsubsection{Reducing large entries}

\begin{lemma}\label{lem_taper}
Let $N\succeq0$ have off-diagonal entries $-\theta C_{ij}$.
At every step of Algorithm~\ref{alg_step},
\begin{equation}\label{eq_taper}
 f_t^\top N f_t\le a_t^\top N a_t+O(T U_t).
\end{equation}
\end{lemma}

\begin{proof}
Put $\chi_i=\chi(s_{ti})$, $q_i=(\chi_i,\sqrt{1-\chi_i^2})$ and $f'_i=a_{ti}\sqrt{1-\chi_i^2}$.
The two components of each unit vector $q_i$ preserve the diagonal terms of the quadratic form.
Expansion gives
\[
 f_t^\top N f_t+(f')^\top N f'
 =a_t^\top N a_t+\frac\theta2\sum_{ij}C_{ij}a_{ti}a_{tj}\|q_i-q_j\|_2^2 .
\]
For $s_{ti}\ge s_{tj}>0$ we have
\[
 \|q_i-q_j\|_2^2\le2|\chi_i-\chi_j|
 \le\frac{2(1+\log_2(s_{ti}/s_{tj}))}{q}\one_{\{s_{ti}>S_0\}} .
\]
The first inequality uses $(\sqrt a-\sqrt b)^2\le|a-b|$ on the second components.
The second follows by counting the dyadic intervals between the two sample values.
Since $(1+\log_2 x)/\sqrt x$ is bounded for $x\ge1$,
\[
 |a_{ti}a_{tj}|\|q_i-q_j\|_2^2
 \lesssim q^{-1}\sqrt{w_i w_j}\,s_{ti}\one_{\{s_{ti}>S_0\}} .
\]
This holds also for $s_{tj}=0$.
Sum over the endpoint with larger $s_{ti}$ using $|C|\sqrt w\le\sqrt w$.
Since $\theta/q=O(T)$ by~\eqref{eq_level_bounds} and $D_{ti}\ge1$, the error is $O(TU_t)$.
Drop the nonnegative quadratic form of $f'$ to obtain~\eqref{eq_taper}.
\end{proof}

\subsubsection{Discrepancies in the squared row norms}

For each step define $m_{ti}=w_i\bar s_{ti}$.
For $0\le j\le T$ write
\begin{equation}\label{eq_prefix}
 e_{ji}=\sum_{t<j}(m_{ti}/w_i-1),\qquad
 \bar m_i^{(j)}=w_i(1+e_{ji}/T),\qquad
 \bar m_i=\bar m_i^{(T)} .
\end{equation}
Thus $\bar m_i$ is the average squared norm supplied at vertex $i$.
The quantity $\bar m_i^{(j)}$ uses the prescribed value $w_i$ for the last $T-j$ steps.
For use in summation by parts define
\[
 I=\{i:w_i/4\le\bar m_i\le4w_i\},\qquad
 \Delta_{ji}=\sum_{t<j}(m_{ti}-\bar m_i).
\]

\begin{lemma}\label{lem_prefix}
For every history and $0\le j\le T$,
\begin{align}
 \sum_i(\sqrt{\bar m_i^{(j)}}-\sqrt{w_i})^2
     &\lesssim\mathcal A_j/\theta,\label{eq_norms}\\
 \frac1T\sum_{t<j}\sum_i D_{ti}a_{ti}^2
     &\le\sum_i D_{ji}\bar m_i^{(j)}+\mathcal B_j/T
      \lesssim 1+(\eta+1/T)\mathcal A_j .\label{eq_sumtrace}
\end{align}
For the partial sums about the final average,
\begin{equation}\label{eq_partial}
 \frac1T\sum_{j=1}^T\sum_{i\in I}\frac{\Delta_{ji}^2}{w_i}
 \lesssim\mathcal A_T/\eta .
\end{equation}
\end{lemma}

\begin{proof}
The same $\bar s_{ti}$ is used for the momentum and for the normalization.
Summing the update in Algorithm~\ref{alg_step} gives the identity
\begin{equation}\label{eq_discrepancy}
 e_j=p_j+\frac1T\sum_{t<j}p_t+\sum_{t<j}r_t^{\rm del}.
\end{equation}
By convexity with zero padding, the $\cL$ value of the middle term is at most $\mathcal B_j$.
For the last term apply Lemma~\ref{lem_scale_change}.
Since $\phi(ca)\le c^2\phi(a)$ for $c\ge1$, convexity applied to the three terms gives $\cL(e_j)\lesssim\mathcal A_j$.
Now
\[
 \phi(Ta)\ge\frac{\theta}{2}\min\{a^2,|a|\},\qquad
 (\sqrt{1+a}-1)^2\le\min\{a^2,|a|\}\quad(a\ge-1).
\]
The first inequality follows by taking $u=V[a]_{[-1,1]}$ in~\eqref{eq_phi}.
These inequalities give~\eqref{eq_norms}.

When $s_{ti}\le S_0$ we have $a_{ti}^2\le m_{ti}$.
The remaining terms with $s_{ti}>S_0$ contribute $U_t$ to the sum before averaging.
Since $D$ is nondecreasing this proves the first inequality of~\eqref{eq_sumtrace}.
Use $\bar m_i^{(j)}\le2w_i+2(\sqrt{\bar m_i^{(j)}}-\sqrt{w_i})^2$, together with
\[
 \sum_i D_{ji}w_i\le 1+4M^2\eta\mathcal B_j,\qquad
 \max_i D_{ji}/\theta\le MV/\theta=M/T ,
\]
to prove the second.

Finally $\Delta_{ji}/w_i=e_{ji}-(j/T)e_{Ti}$.
On $I$, $|\Delta_{ji}|\le T\bar m_i\le4Tw_i$ by nonnegativity.
Thus $\phi(\Delta_{ji}/w_i)\ge\eta\Delta_{ji}^2/(8w_i^2)$.
The $\cL$ value of $e_j-(j/T)e_T$ is $O(\mathcal A_j+\mathcal A_T)$ by the preceding convexity argument.
Average over $j$, using $T^{-1}\sum_{j=1}^T\mathcal A_j\le2\mathcal A_T$ from~\eqref{eq_costs}.
\end{proof}

\subsubsection{The value after normalization}

For the proof only, introduce the $2n$-by-$2n$ block diagonal matrix $\mathcal C=\diag(C,\diag d)$ and the columns
\begin{equation}\label{eq_yfactor}
 Y_t=\begin{pmatrix} f_t\\(\sqrt{m_{ti}-f_{ti}^2})_{i=1}^n\end{pmatrix},\qquad
 Y=T^{-1/2}[\,Y_0\ \cdots\ Y_{T-1}\,] .
\end{equation}
The bottom coordinates represent the slack in~\eqref{eq_dual}.
In exact arithmetic $m_{ti}-f_{ti}^2$ can be positive only at $\widetilde x_{ti}=\theta d_i$.
Multiply both rows $i,n+i$ of $Y$ by $\rho_i=\sqrt{w_i/\bar m_i}$ to obtain $Q$.
For $\bar m_i=0$ set $\rho_i=1$ and give row $n+i$ the prescribed norm $\sqrt{w_i}$ in a new column.
Pad $Y$ with zeros in new columns.
The upper rows of $Q$ are $\sqrt{w_i}v^{\rm out}_i$, and the squared norms of the lower rows supply the missing mass.
Hence
\begin{equation}\label{eq_factor}
 \mathcal C\bullet QQ^\top=J(v^{\rm out})/Z\le\omega,\qquad
 \F{Y-Q}^2=\sum_i(\sqrt{\bar m_i}-\sqrt{w_i})^2 .
\end{equation}

Write $D_t^\oplus=\diag(D_t,D_t)$ and $X_t^\oplus=\diag(\widetilde x_t,\widetilde x_t)$, the latter denoting the diagonal matrix with the price vector repeated twice.
Define
\[
 M_t=X_t^\oplus-\theta\mathcal C,\qquad N_t=M_t+4L D_t^\oplus .
\]

\begin{lemma}\label{lem_quadratic}
If $\widetilde A_t\succeq-2LI$ for every $t<T$, then
\begin{equation}\label{eq_quadratic}
 0\preceq N_t\preceq O(\theta) I_{2n},\qquad
 -N_t\preceq M_t\preceq N_t,\qquad
 \frac1T\sum_{t<T}Y_t^\top N_tY_t\lesssim L+\mathcal A_T .
\end{equation}
\end{lemma}

\begin{proof}
Every price is $O(\theta)$.
Indeed $|\widetilde x_{ti}-x_{ti}|\le V$, $0\le z_{ti}\le MV/4$ and the changes in $LD_t$ telescope.
Use $TV=\theta$ and $L\le T$.
The lower bound on $\widetilde A_t$ and the floor $\widetilde x_t\ge\theta d$ give $M_t\succeq-2LD_t^\oplus$, proving the matrix inequalities.

For the upper left block $N_{t,+}$ of $N_t$ we have
\[
 a_t^\top N_{t,+}a_t=b_t^\top(\widetilde A_t+4LI)e^{-\widetilde A_t}b_t
 \le20L\sum_i D_{ti}a_{ti}^2+n e^{-10L}.
\]
Indeed $(x+4L)e^{-x}\le e^{-10L}$ at eigenvalues $x>16L$, and $x+4L\le20L$ elsewhere.
Apply Lemma~\ref{lem_taper} to $N_{t,+}$ to replace $a_t$ by $f_t$ at cost $O(TU_t)$.
The bottom coordinates contribute at most $4L\sum_i D_{ti}m_{ti}$ since the diagonal of $M_t$ there vanishes wherever the slack is positive.
Average over $t$, use $D_t\preceq D_T$ and~\eqref{eq_sumtrace} at $j=T$.
Both $L\eta$ and $L/T$ are bounded by absolute constants, so the result is $O(L+\mathcal A_T)$.
\end{proof}

\begin{lemma}\label{lem_primal}
If $\widetilde A_t\succeq-2LI$ throughout the block, then
\begin{equation}\label{eq_primal}
 \frac1T\sum_{t<T}w^\top\widetilde x_t-\theta\,J(v^{\rm out})/Z
 \lesssim L+\mathcal A_T .
\end{equation}
\end{lemma}

\begin{proof}
Put $R'=\diag(\rho,\rho)$ with the diagonal entries $\rho_i$ repeated twice.
Expand the square at $Y$ and use $\mathcal C\succeq0$.
The new columns in $Q$ are orthogonal to the column coordinates of $Y$, so
\begin{equation}\label{eq_expand}
 \theta\,\mathcal C\bullet QQ^\top\ge
 \frac1T\sum_{t<T}Y_t^\top(2R'-I_{2n})(X_t^\oplus-M_t)Y_t .
\end{equation}
The average term involving $M_t$ is $O(L+\mathcal A_T)$ in absolute value.
Indeed $-N_t\preceq M_t\preceq N_t$ gives
$|u^\top M_t v|\le(u^\top N_tu)^{1/2}(v^\top N_tv)^{1/2}$.
Apply Cauchy-Schwarz to the sum with $2R'-I_{2n}=I_{2n}+2(R'-I_{2n})$ and use~\eqref{eq_quadratic} and
\[
 \theta\F{(R'-I_{2n})Y}^2\le\theta\F{Q-Y}^2\lesssim\mathcal A_T
\]
by~\eqref{eq_factor} and~\eqref{eq_norms}.

For the price term in~\eqref{eq_expand} it remains to bound
\[
 \frac1T\sum_{t,i}\widetilde x_{ti}\big(w_i-(2\rho_i-1)m_{ti}\big).
\]
Outside $I$ we have $w_i+|2\rho_i-1|\bar m_i\lesssim(\sqrt{w_i}-\sqrt{\bar m_i})^2$.
Since the prices are $O(\theta)$, these coordinates cost $O(\mathcal A_T)$ by~\eqref{eq_norms}.
On $I$, replacing $m_{ti}$ by $\bar m_i$ leaves the same bound since $w_i-(2\rho_i-1)\bar m_i=(\sqrt{w_i}-\sqrt{\bar m_i})^2$.

For the difference use $\Delta_{0i}=\Delta_{Ti}=0$ and sum by parts.
The remaining sum equals
\begin{equation}\label{eq_parts}
 \frac1T\sum_{j=1}^{T-1}\sum_{i\in I}(2\rho_i-1)\Delta_{ji}
 \big(u'_{ji}+z_{j-1,i}+L(D_{ji}-D_{j-1,i})\big),
\end{equation}
where $u'_j=\widetilde x_j-x_j$.
For the first term use $|2\rho_i-1|\le3$ on $I$ and $\sum_i w_i(u'_{ji})^2\le\sum_i w_i u_{ji}^2\le2\eta\cL(p_j)$ by~\eqref{eq_phi}.
Cauchy-Schwarz and~\eqref{eq_partial} give $O(\mathcal A_T)$ after averaging.
For the two nonnegative price increments use $|\Delta_{ji}|\le4Tw_i$ on $I$ and
\[
 \sum_t w^\top z_t+L w^\top(D_T-I)\one\lesssim\mathcal B_T
\]
from~\eqref{eq_scale_change} and $L\eta=O(1)$.
This also gives $O(\mathcal A_T)$, proving~\eqref{eq_primal}.
\end{proof}

\subsection{Contraction of the dual gap}\label{sec_block_proof}

\begin{proof}[Proof of Lemma~\ref{lem_contraction}]
Use exact operations for the moment.
Let $\sigma$ be the first $t$ with $\Tr e^{-A_t}>e^L$, or $T$ if there is none before $T$.
Let $\mathcal G_0$ be the event that the trace bound holds at every step including $T$.
The stopping time is for the proof only.
Multiply~\eqref{eq_drift} by $\one_{\{t<\sigma\}}$, take expectations and sum to get
\begin{equation}\label{eq_stopped}
 \E[\Phi_\sigma+c_1'\mathcal B_\sigma]\le B_0+O(L),
\end{equation}
since $\Phi_0\le B_0+ne^{-L}$ by~\eqref{eq_start} and $\eta T=V\le L$.
By~\eqref{eq_scale_change} and the choice of $c_v$ we have for any $j\le T$
\begin{equation}\label{eq_dcost}
 L w^\top D_j\one\le L+(c_1'/2)\mathcal B_j .
\end{equation}
Indeed when $MV>1$ we can make $4M^2L\eta\le c_1'/2$ and otherwise $D_j=I$.

On $\mathcal G_0$, $A_T\succeq-LI$ and $x_T\ge\theta d$, so $x_{\rm out}=x_T+LD_T\one$ is feasible.
Use~\eqref{eq_dcost} to bound the shift from $x_T$ to $x_{\rm out}$.
On $\mathcal G_0^c$, $\Phi_\sigma\ge e^L/2+\cL(p_\sigma)$ since the prices are nonnegative, $\omega\le1$ and $\theta\le2^{L/50}$.
Consequently~\eqref{eq_stopped} gives, with $c_2'>0$ absolute,
\begin{equation}\label{eq_stopped_first}
 \E[\one_{\mathcal G_0}(w^\top x_{\rm out}-\theta\omega)]
   +c_2'\E\mathcal A_\sigma+\tfrac12 e^L\Pr(\mathcal G_0^c)
 \le B_0+O(L).
\end{equation}
All three terms on the left are nonnegative.
In particular $\Pr(\mathcal G_0^c)\le2^{-L/2}$ by~\eqref{eq_start}.

For each $t<\sigma$ we have $A_t\succeq-LI$.
The prediction satisfies $|u'_{ti}|\le D_{ti}/M$ by Lemma~\ref{lem_scale_change}, so $\widetilde A_t\succeq-2LI$.
Also $D_{ti}\le MV\le L$ and $\widetilde x_t\ge\theta d$.
The upper bound in~\eqref{eq_spectrum} follows from the coordinate bound in the proof of Lemma~\ref{lem_quadratic}.
Thus $\widetilde x_t+2LD_t\one$ is a feasible scaled price and
$w^\top\widetilde x_t\ge\theta\omega-2L w^\top D_t\one$.
On $\mathcal G_0$ apply~\eqref{eq_primal} and~\eqref{eq_dcost} to obtain
\[
 \theta(\omega-J(v^{\rm out})/Z)\lesssim L+\mathcal A_T .
\]
Taking expectations on this event and using~\eqref{eq_stopped_first} proves~\eqref{eq_block_primal}.

We need a second estimate of the dual error to obtain a strict contraction.
For every $j<T$, sum~\eqref{eq_drift} from $j$ until $\sigma$ on $\{j<\sigma\}$.
Since $\Phi_\sigma$ is positive on $\mathcal G_0^c$, this gives
\[
 \E[\one_{\mathcal G_0}\Phi_T]\le \E[\one_{\{j<\sigma\}}\Phi_j]+O(L).
\]
Average over $j$.
The contribution from $\cL(p_j)$ is at most $\E\mathcal B_\sigma$.
The trace contribution satisfies
\begin{equation}\label{eq_average_trace}
 \frac1T\E\sum_{t<\sigma}\Tr e^{-A_t}
 \le\frac{e^{1/M}}T\E\sum_{t<\sigma}\Tr e^{-\widetilde A_t}
 =\frac{e^{1/M}}T\E\sum_{t<\sigma}\sum_i D_{ti} a_{ti}^2
 \lesssim 1+\E\mathcal A_\sigma .
\end{equation}
The inequality on the left uses the eigenvalue bound from $|u'_{ti}|\le D_{ti}/M$.
The equality uses~\eqref{eq_diagonal} since $t<\sigma$ is determined before drawing $b_t$.
For the last inequality use~\eqref{eq_sumtrace} at $j=\sigma$.

The average of the price terms on $\mathcal G_0^c$ costs at most $O(\theta 2^{-L/2})$ by the coordinate bounds.
On $\mathcal G_0$ use $w^\top x_t\le w^\top\widetilde x_t+w^\top D_t\one/M$, followed by~\eqref{eq_primal} and $J(v^{\rm out})/Z\le\omega$.
Including the final shift by~\eqref{eq_dcost} gives
\begin{equation}\label{eq_stopped_second}
 \E[\one_{\mathcal G_0}(w^\top x_{\rm out}-\theta\omega)]
 \le C_5(L+\E\mathcal A_\sigma).
\end{equation}
Take the convex combination of~\eqref{eq_stopped_first} and~\eqref{eq_stopped_second} with weight $\rho_1=C_5/(C_5+c_2')$ on the first.
The terms involving $\E\mathcal A_\sigma$ cancel.
This proves~\eqref{eq_block_dual}.

Lemma~\ref{lem_finite_price} in Appendix~\ref{sec_update_precision} gives the same estimates with adjusted absolute constants for the rounded computation, with $\mathcal G_1$ obtained by excluding numerical failures as well.
The dimension in~\eqref{eq_vectors} is $T=O(KL/\ell_K)$.
Each step uses one product from Theorem~\ref{thm_products} and $O(mL)$ other operations, including drawing the signs and evaluating~\eqref{eq_atten}.
Multiplying~\eqref{eq_product} by $T$ and adding $O(KL^2)$ for the coefficients proves the work bound since $\ell_K=O(L)$.
\end{proof}

\section{Rounding the vectors}\label{sec_round}

For vectors in the unit ball put $z_{ij}=\ip{v_i}{v_j}$ and
$\val(v)=\sum_{ij\in E}c_{ij}(1-z_{ij})/2$.
All signs in $J$ in this section are negative.
Write $p(z)=\arccos(z)/\pi$.
We first account for the difference between $\val(v)$ and $J(v)$.

\begin{lemma}\label{lem_deficit}
Let $d'_i=1-\|v_i\|_2^2$ and let $e_i$ be mutually orthogonal unit vectors in new coordinates.
For $\lambda_1=1/256$ hyperplane rounding of the unit vectors
\begin{equation}\label{eq_deficit_vectors}
 u_i=\frac{v_i+\sqrt{(1-\lambda_1)d'_i}\,e_i}{\sqrt{1-\lambda_1d'_i}}
\end{equation}
has expected weight at least
$\GW\val(v)+2^{-20}\sum_i \pi_i d'_i\ge\GW J(v)$.
\end{lemma}

\begin{proof}
On one edge put $z=z_{ij}$, $d=d'_i+d'_j$ and $z'=\ip{u_i}{u_j}$.
The multiplier of $z$ is between $1+\lambda_1 d/2$ and $1+\lambda_1d$ by the bounds on the two inverse square roots.
In particular $(1-\lambda_1d)^{-1/2}\le1+\lambda_1d$ since $d\le2$.
We show that $p(z')\ge\GW(1-z)/2+2^{-20}d$.

For $z\le-1/10$ the increase $p(z')-p(z)$ is at least $\lambda_1d/(20\pi)$ by the derivative of $p$.
For $-1/10\le z\le0$ we have $p(z')\ge1/2$ and $\GW(1-z)/2\le(8/9)(11/20)$ by taking $\alpha=2\pi/3$ in~\eqref{eq_ratio}.
For $z\ge0$, the arithmetic-geometric mean inequality gives $1-z\ge d/2$.
Thus $1-z'\ge (1-2\lambda_1)(1-z)$ and
\[
 p(z')\ge\frac{\sqrt{2(1-z')}}{\pi}
       \ge\frac{\sqrt{2(1-2\lambda_1)}}{\pi}(1-z)
       \ge \left(\frac{\GW}{2}+2^{-18}\right)(1-z).
\]
Sum with the edge weights and use $\sum_{ij\in E}c_{ij}(d'_i+d'_j)=2\sum_i \pi_i d'_i$.
\end{proof}

For the next three procedures use unit vectors $u_i=v_i+\sqrt{d'_i}\,e_i$.
This leaves all the inner products between distinct vertices unchanged.
Partition the edges into
\begin{equation}\label{eq_edge_sets}
 E_T=\{ij:-3/4\le z_{ij}\le-3/5\},\quad
 E_Z=\{ij:z_{ij}\ge9/10\},\quad E_N=E\setminus(E_T\cup E_Z).
\end{equation}
For $F\subseteq E$ let $W_F$ denote its weight, $\val_F$ its part of $\val(v)$, and
\[
 s_F=\sum_i \pi_i\sum_{j:ij\in F}P_{ij}^2 .
\]
Then $s_F\le W_F$ and $s_{E_T}+s_{E_Z}+s_{E_N}=s$.

\begin{lemma}\label{lem_extra}
Ordinary hyperplane rounding of $u$ has expected weight at least $\GW\val(v)+c_1\val_{E\setminus E_T}$.
For $h_i=\sum_{j:ij\in E_Z}P_{ij}$ and $t_i=\lambda_0 h_i$ with a sufficiently small absolute $\lambda_0>0$, hyperplane rounding of
$\sqrt{1-t_i^2}\,u_i+t_i e'_i$ has expected weight at least $\GW\val(v)+c_2 s_{E_Z}$.
Here $e'_i$ are mutually orthogonal unit vectors in further new coordinates and $c_1,c_2>0$ are absolute constants.
\end{lemma}

\begin{proof}
The ratio in~\eqref{eq_ratio} has a unique minimum at the positive solution of $\tan(\alpha/2)=\alpha$.
This follows by differentiation and strict convexity of $\tan(\alpha/2)$.
The angle lies between $2.3$ and $2.4$, so its cosine belongs to $(-3/4,-3/5)$.
Outside this interval of correlations the ratio exceeds $\GW$ by an absolute constant.
This proves the first assertion.

In the second procedure the new correlation is $z'=z\sqrt{1-t_i^2}\sqrt{1-t_j^2}$.
For $z\ge9/10$, $p(z')\ge p(z)$ and $p(z')\ge\max(t_i,t_j)/\pi$.
Also $p(z)/2\ge\GW(1-z)/2$ there by $\arccos z\ge\sqrt{2(1-z)}$.
Averaging the two lower bounds for $p(z')$ gives a surplus of at least $(t_i+t_j)/(4\pi)$ on these edges.

For $-9/10\le z\le0$ the loss in $p$ is at most $C(t_i^2+t_j^2)$ by the derivative bound.
For $z<-9/10$ the original surplus is bounded below by a positive constant, so the new surplus is nonnegative for sufficiently small $\lambda_0$ by uniform continuity.
For $0\le z<9/10$ the probability cannot decrease.
Summing gives a surplus of at least
\[
 \left(\frac{\lambda_0}{2\pi}-2C\lambda_0^2\right)\sum_i \pi_i h_i^2
 \ge c_2 s_{E_Z}.
\]
\end{proof}

\subsection{Shifting the hyperplane decisions}

For the fourth procedure we use the Gaussian shifts of Buhai et al.~\cite[Section 3]{buhai} on $E_T$.
We give the gain calculation to specify exactly how much control of the triples is needed.
Let $g$ be a standard Gaussian vector in the space of the $u_i$ and put $X_i=\ip{g}{u_i}$.
For $ij\in E_T$ set
\begin{equation}\label{eq_residuals}
 W_i=\sum_{l:il\in E_T}c_{il},\qquad p_{ij}=\frac{c_{ij}}{W_i},\qquad
 \rho_{ij}=-z_{ij},\qquad h_{ij}=\frac{-X_j-\rho_{ij}X_i}{\sqrt{1-\rho_{ij}^2}} .
\end{equation}
Each $h_{ij}$ is standard normal and $X_i$ is independent of the family $(h_{ij})_j$.
Take $K_0=C_0 H$ for a sufficiently large integer $C_0$ and let $\eta_0=\sqrt{1-1/K_0}$.
With $\Phi_{\rm N}$ the standard normal distribution function, define
\begin{equation}\label{eq_fshift}
 \psi_i=\sum_j p_{ij}\sgn(h_{ij}),\qquad
 f_i=\sum_j p_{ij}
 \left[2\Phi_{\rm N}\left(\frac{\eta_0 h_{ij}}{\sqrt{1-\eta_0^2}}\right)-1\right].
\end{equation}
The sums are over neighbors in $E_T$ and are zero when $W_i=0$.
Put $A_i=\E[f_i\psi_i]$ and $A_*=\sum_i W_i A_i$.
The procedure returns the signs of $X_i+\lambda f_i$, where $\lambda=c_3/\sqrt{K_0}$ for a sufficiently small absolute $c_3>0$.
Only $f_i$ is needed for the computation.

\begin{lemma}[Gaussian shift estimate]\label{lem_shift_gain}
The expected increase on $E_T$ over ordinary hyperplane rounding is at least $c_4 A_*/\sqrt{K_0}$ for an absolute $c_4>0$.
\end{lemma}

\begin{proof}
We specialize the calculation of~\cite[Lemmas 3.12-3.20]{buhai}.
For a bounded function $\psi$ of a standard Gaussian vector define
$T_a\psi(x)=\E_z\psi(ax+\sqrt{1-a^2}\,z)$ with $z$ an independent standard Gaussian.
Then $f_i=T_{\eta_0}\psi_i$, since each $h_{ij}$ is a linear form of norm one.
The operators are self-adjoint in Gaussian measure by symmetry of two correlated Gaussians and satisfy $T_aT_b=T_{ab}$ by addition of independent Gaussians.
Consequently
\[
 \E f_i^2\le \E(T_{\sqrt{\eta_0}}\psi_i)^2=A_i .
\]
The inequality follows from Jensen's inequality.

For each incident edge we need the following estimate for $0<t\le c/\sqrt{K_0}$ for a sufficiently small absolute $c>0$.
\begin{equation}\label{eq_small_interval}
 \E\big[|f_i|\one_{\{|h_{ij}|\le t|f_i|\}}\big]\lesssim t\sqrt{K_0}\, A_i .
\end{equation}
Take $h=h_{ij}$ as one Gaussian coordinate and denote the others by $z$.
By~\eqref{eq_fshift}, $f_i(h,z)$ is $O(\sqrt{K_0})$-Lipschitz in $h$, since the other residuals have coefficients of absolute value at most one on this coordinate.
On the event in~\eqref{eq_small_interval} we therefore have $|f_i(h,z)|\le2|f_i(0,z)|$.
Integrating in $h$ bounds the left side by $C t\,\E_z f_i(0,z)^2$.
To estimate the last expectation, write $f_i=T_{\sqrt{\eta_0}}(T_{\sqrt{\eta_0}}\psi_i)$ and use Jensen's inequality for the outer operator.
After averaging in $z$ only the first coordinate differs from a standard Gaussian, having variance $1-\eta_0$.
Its density divided by the standard density is at most $(1-\eta_0)^{-1/2}\lesssim\sqrt{K_0}$.
This proves~\eqref{eq_small_interval}.

First change only the sign at $i$ on the edge $ij$.
Condition on the projection of $g$ perpendicular to $u_i$ and integrate in $X_i$.
With $\varphi$ the standard normal density, the expected change divided by $c_{ij}$ is
\[
 \E\int_0^{\lambda f_i}\varphi(t)
 \sgn\big(\sqrt{1-\rho_{ij}^2}\,h_{ij}-\rho_{ij}t\big)\dd t .
\]
This follows by putting $X_i=-t$ on the interval where its sign changes.
Replacing $\varphi(t)$ by $\varphi(0)$ costs $O(\lambda^2\E f_i^2)$.
Replacing the sign by $\sgn(h_{ij})$ costs $O(\lambda^2\sqrt{K_0}A_i)$ by~\eqref{eq_small_interval}, since a change requires $|h_{ij}|\le C\lambda |f_i|$.

The error in adding the two single-vertex changes is at most twice the probability that both signs change, in units of $c_{ij}$.
On the part of this event with $|f_i|\ge|f_j|$ we have $|X_i|\le\lambda|f_i|$ and $|h_{ij}|\le C\lambda |f_i|$.
By independence of $X_i$ from $(f_i,h_{ij})$ and~\eqref{eq_small_interval}, this probability is $O(\lambda^2\sqrt{K_0} A_i)$.
Interchanging $i,j$ handles the other part.
Summing the leading terms and errors over the edges gives an increase of at least
$\varphi(0)\lambda A_*-C\lambda^2\sqrt{K_0}A_*$.
Choose $c_3$ sufficiently small.
\end{proof}

\begin{lemma}\label{lem_shift_mass}
If $s_{E_T}\ge s/2$ and $\alpha(\mathcal B(v))\le2^{-14}s^2$, then $A_*\gtrsim s/\sqrt{K_0}$.
\end{lemma}

\begin{proof}
We modify the correlation estimate in~\cite[Lemma 3.10]{buhai}.
Fix $i$ with $W_i>0$.
Let $R_{jl}=\E[h_{ij}h_{il}]$ for its neighbors in $E_T$.
Call a neighbor $j$ large at $i$ if $P_{ij}\ge\bar s/8$.
If $j\ne l$, at least one of $j,l$ is large and $H_{ijl}(v)\ge-1/20$, then
\begin{equation}\label{eq_residual_corr}
 R_{jl}=\frac{z_{jl}-\rho_{ij}\rho_{il}}
 {\sqrt{1-\rho_{ij}^2}\sqrt{1-\rho_{il}^2}}
 \ge -\frac{(1-\rho_{ij})(1-\rho_{il})+1/20}
 {\sqrt{1-\rho_{ij}^2}\sqrt{1-\rho_{il}^2}}\ge-1/2 .
\end{equation}
The last inequality uses $3/5\le\rho_{ij},\rho_{il}\le3/4$.
When the two neighbors are small we use positive semidefiniteness instead.

The Gaussian sign identity $\E[\sgn X\sgn Y]=(2/\pi)\arcsin(\E[XY])$ for jointly standard normal $X,Y$ follows from the hyperplane separation probability.
Apply it to $T_{\eta_0}\psi_i$ and $\psi_i$ and expand $\arcsin$ to get
\begin{equation}\label{eq_asin}
 A_i=\frac2\pi\sum_{b'\ge0} c_{b'}\eta_0^{2b'+1}Q_{i,2b'+1},\qquad
 Q_{i,r}=\sum_{j,l}p_{ij}p_{il} R_{jl}^r,\qquad
 c_{b'}=\frac{\binom{2b'}{b'}}{4^{b'}(2b'+1)} .
\end{equation}
For each positive integer $r$ the entries $R_{jl}^r$ form a Gram matrix of tensor powers.
Thus $Q_{i,r}\ge0$, and the part of $Q_{i,r}$ with both neighbors small is nonnegative as well.
The large diagonal entries give
\[
 \sum_i W_i\sum_{j\ {\rm large}}p_{ij}^2
 \ge 2\sum_i \pi_i\sum_{\substack{j\ {\rm large}\\ij\in E_T}}P_{ij}^2
 \ge 2(s_{E_T}-\bar s/8)\ge3s/4 ,
\]
using $W_i\le2\pi_i$ and $\sum_{j\ {\rm small}}P_{ij}^2\le\bar s/8$.

Omit from $\sum_i W_i Q_{i,r}$ all vertices with $W_i/(2\pi_i)<s/32$.
Their contribution is nonnegative and their large diagonal terms total at most $s/16$.
At every remaining vertex $W_i p_{ij}p_{il}\le64\alpha_{ijl}/s$, with the same expression for the reversed order of the neighbors.
For odd $r$, the off-diagonal terms with a large endpoint contribute at least $-2\cdot2^{-r}$ by~\eqref{eq_residual_corr} and $\sum_i W_i\le2$, except for the triples in $\mathcal B(v)$ and their reversals.
Use $R_{jl}\ge-1$ on those triples.
For $r=2b'+1$ and $K_0\le b'\le2K_0$ it follows that
\[
 \sum_i W_iQ_{i,r}\ge \frac{3s}4-\frac{s}{16}-2\cdot 2^{-r}
              -\frac{128}{s}\alpha(\mathcal B(v))\ge s/2 .
\]
On these indices $\eta_0^{2b'+1}$ is bounded below by an absolute positive constant and $c_{b'}\asymp(b'+1)^{-3/2}$ by Stirling's formula.
Summing just these terms of~\eqref{eq_asin} proves the lemma.
\end{proof}

\begin{lemma}\label{lem_round}
If $\alpha(\mathcal B(v))\le 2^{-14}s^2$, at least one of the four procedures has expected weight at least
\begin{equation}\label{eq_round_gain}
 \GW J(v)+c_5 s/H
\end{equation}
for an absolute $c_5>0$.
\end{lemma}

\begin{proof}
If $s_{E_Z}\ge s/4$ use the second rounding in Lemma~\ref{lem_extra}.
If $s_{E_N}\ge s/4$ use the first one and $\val_{E_N}\ge W_{E_N}/20\ge s_{E_N}/20$.
Otherwise $s_{E_T}\ge s/2$.
Lemmas~\ref{lem_shift_gain} and~\ref{lem_shift_mass} give a gain of at least $c_6 s/H$ on $E_T$.
If $\GW\val_{E\setminus E_T}\le c_6 s/(2H)$, discard the contribution outside $E_T$ in lower bounding the shifted rounding.
In the opposite case the first assertion of Lemma~\ref{lem_extra} suffices.
In every case one of the last three procedures gives $\GW\val(v)+\Omega(s/H)$ in expectation.
Average this bound with Lemma~\ref{lem_deficit} and use $2^{-21}>\GW\kappa$.
\end{proof}

\section{The oracle and the multiplicative weights analysis}\label{sec_game}

\subsection{Implementing the oracle}\label{sec_mw_impl}

For a distribution $p$ on $\mathcal I$ we approximate $F_p$ in~\eqref{eq_payoff} by sampling indices from $p$.
The signed SDP solver chooses its vectors after seeing the sample, so the approximation must hold simultaneously for all choices of vectors.

\begin{lemma}\label{lem_sample}
Let $p'$ be the empirical distribution of $N$ independent samples from $p$.
For any fixed $\tau>0$, $N=O_\tau(n+\log(1/\nu))$ samples suffice to give, with probability at least $1-\nu$,
\begin{equation}\label{eq_sample}
 \sup_{\|v_i\|_2\le1}\left|\sum_u(p'_u-p_u) H_u(v)\right|\le\tau .
\end{equation}
\end{lemma}

\begin{proof}
For sign assignments apply Hoeffding's inequality and a union bound over $2^n$ assignments.
Use also the same bound on the constant part of the sum in~\eqref{eq_sample}.
Each sampled number has absolute value at most four.
With the indicated sample size both errors are at most $\tau/10$ with probability at least $1-\nu$.
Write the linear part in the Gram entries as $\sum_{i<j} M_{ij}z_{ij}$.
Its absolute value on every sign assignment is then at most $\tau/5$.

For completeness we give the Gaussian comparison for this step, as in~\cite[proof of Theorem 1.1]{pisier}.
Complete the vectors to unit vectors by adding orthogonal components.
Let $r_{ij}$ be the expected product of two hyperplane signs.
Then $z_{ij}=\sin(\pi r_{ij}/2)$ for $i\ne j$.
For every positive integer $l$, the entries $r_{ij}^l$ are the expected products of signs obtained by multiplying $l$ independent assignments coordinatewise.
Thus $|\sum_{i<j} M_{ij}r_{ij}^l|\le\tau/5$.
The sum of absolute coefficients in the series for $\sin(\pi x/2)$ is $\sinh(\pi/2)<3$.
Adding the constant term proves~\eqref{eq_sample}.
\end{proof}

\begin{lemma}\label{lem_mw_oracle}
The oracle of Section~\ref{sec_mw_oracle} can be implemented using one call to a solver with the output guarantees of Theorem~\ref{thm_signed} and $O(mL^2/s)$ additional word operations on every run.
The signed graph has $O(m)$ edges and $s'\le s+36b$, and the call uses $K_f=K(b)$.
\end{lemma}

\begin{proof}
Fix $p$ and take $c_b$ small enough that $b\le1/100$.
Draw $N=C_N(n+L)$ indices from $p$ and let $p'$ be their empirical distribution.
Choose the integer $C_N$ as in Lemma~\ref{lem_sample} for $\tau=10^{-5}$ and $\nu=2^{-L/4}$.

\paragraph{Sampling.}
Form cumulative sums of the integer numerators of $p$.
To draw an index, generate a uniform integer from one to the common denominator and locate it by binary search.
Use rejection sampling from the next power of two, substituting index $0$ after $O(L)$ unsuccessful attempts.
With a sufficiently large constant, the probability of any substitution is at most $2^{-L/4}$.
Coupling to independent draws without the cutoff shows that~\eqref{eq_sample} fails with probability at most $2\cdot 2^{-L/4}$.

\paragraph{The signed graph.}
Start with the original edges of sign $-1$.
For each sampled triple $(i,j,l)$, including repetitions, add the three edges $ij,il,jl$ of sign $+1$ and weight $2b/N$ each.
Index $0$ adds no edge.
If $r$ triples were sampled, put $\zeta=2br/N$ and divide all weights by $W=1+3\zeta$.
The original integer representation and the $O(L)$-bit numerator and denominator of $b$ give a common denominator of $O(L)$ bits for the normalized weights.
There are at most $3N=O(m)$ new edges, of total weight at most $6b$ before normalization.
Thus the directed weights change by at most $12b$ in $\ell_1$, and Lemma~\ref{lem_s} gives $s'\le s+36b$.

Write $J'$ for the objective on this signed graph.
Call the solver with $K_f=K(b)$, obtaining $(v,B')$, and set $B=WB'-\zeta$.
For each sampled triple, its three edges contribute $(b/N)H_{ijl}(v)$ after subtracting $2b/N$, apart from the terms with coefficient $\kappa$.
These terms are nonnegative and their total coefficient is at most $6\kappa b$.
Consequently
\begin{equation}\label{eq_conversion}
 0\le WJ'(v)-\zeta-F_{p'}(v)\le6\kappa b
 \qquad(\|v_i\|_2\le1).
\end{equation}
For every sample, $W\max_v J'(v)-\zeta\ge\max_v F_{p'}(v)\ge\PER$.
Thus~\eqref{eq_signed_out} gives $\Pr(B<\PER)\le 2^{-L/8}$.
Also $B\le(1+6b)(1+\kappa)<2$ on every run.

\paragraph{Expected error.}
Conditionally on the signed graph, $\E[(B'-J'(v))_+]\le 1/K(b)$.
By~\eqref{eq_conversion},
\[
 (B-F_p(v))_+
 \le W(B'-J'(v))_++6\kappa b+|F_{p'}(v)-F_p(v)|.
\]
The last term is at most $\tau b$ on the event in~\eqref{eq_sample} and at most $6b$ always, since $-2\le H_u(v)\le4$.
Using $W<2$ and $1/K(b)\le10^{-6}b$ gives
\[
 \E[(B-F_p(v))_+]\le b\big(2\cdot10^{-6}+6\kappa+10^{-5}+12\cdot2^{-L/4}\big)
 \le10^{-4}b .
\]

\paragraph{Constraint estimates.}
Set $h_0=0$.
Project the vectors $v_i$ to $q=O(L)$ dimensions using a fresh matrix of independent standard Gaussians divided by $\sqrt q$.
By the Johnson-Lindenstrauss estimate~\cite{jl}, the squared norms of the rows and all pairwise sums are preserved to relative error $10^{-5}$ except with probability at most $2^{-L/4}$.
Indeed, for each nonzero vector the ratio of squared norms has the law of a chi-squared variable with $q$ degrees of freedom divided by $q$.
Use its exponential tail bound and a union bound.
By polarization each inner product changes by at most $3\cdot10^{-5}$.
Compute $H_u$ on the projected rows, clip to $[-2,4]$ and round to the nearest multiple of $2^{-12}$ to obtain $h_u$.
Appendix~\ref{sec_finite} bounds the numerical error before clipping by $10^{-4}$ except with probability at most $2^{-L/4}$.
Thus the error in every $h_u$ is below $10^{-3}$ on these events.
Combining the two failure probabilities with $2^{-L/8}$ proves the probability bound in~\eqref{eq_mw_oracle}.

\paragraph{Work.}
The output rows are dyadic of dimension $q_1=O(K(b)L/\ell_{K(b)})=O(L/s)$ since $K(b)\asymp H/s$ and $\ell_{K(b)}\asymp H$.
The representation of $B$ has $O(L)$ bits by Appendix~\ref{sec_finite}.
Sampling and constructing the graph cost $O(|\mathcal I|+mL^2)$ operations including the random bits.
Generating the projection, applying it and evaluating the constraints cost
\[
 O\big((n+L)q_1 L+|\mathcal I|L\big)=O(mL^2/s)
\]
operations since $|\mathcal I|=O(m/s)$.
\end{proof}

\subsection{Analysis of the multiplicative weights algorithm}\label{sec_mw_analysis}

We now use only the specification in Section~\ref{sec_mw_oracle}.
Take $c_b$ small enough that $4b\le c_5s/H$ in Lemma~\ref{lem_round}.
Choose a sufficiently small dyadic constant $0<\gamma\le1/8$ and then a sufficiently large integer $C_R$ as in the proof below.
Before rounding to a cut, shrink each row of $R^{-1/2}[\,v^1\ \cdots\ v^R\,]$ by a factor $1-b/10^6$ and round it to dyadic entries with Euclidean error at most $b/10^7$.
This gives the vectors $v_i$ of Algorithm~\ref{alg_game}, each of norm at most one.

\begin{lemma}\label{lem_game}
For any oracle as in Section~\ref{sec_mw_oracle}, the vectors $v$ and the bound $B$ in Algorithm~\ref{alg_game} satisfy the following inequalities with probability at least $15/16$.
\begin{equation}\label{eq_game}
 \PER\le B\le 2,\qquad J(v)\ge B-b/100,\qquad
 \alpha(\mathcal B(v))>2^{-14}s^2\ \Longrightarrow\ J(v)\ge B+b/25 .
\end{equation}
\end{lemma}

\begin{proof}
Initially $a_0=1$, $\alpha_u/2\le a_u\le\alpha_u$ for $u\in\mathcal T$ and $\sum_{u\in\mathcal T}\alpha_u\le1$.
Hence $p_{1,0}\ge1/2$ and $p_{1u}\ge\alpha_u/4$ for each triple.
The initial weights are powers of two with a common denominator of $O(L)$ bits, since every positive $\alpha_u$ is at least inverse polynomial in $m$.
Each multiplier $1-\gamma h_{tu}$ lies in $[1/2,5/4]$ and is dyadic with $O(1)$ bits.
Thus all weights stay positive and their representation with a common denominator grows by at most a constant number of bits per round.
As $R=O(L)$, each $p_t$ has a common denominator of $O(L)$ bits.

The guarantees in~\eqref{eq_mw_oracle} apply conditionally on all previous rounds.
By a union bound, $B_t\ge\PER$ and $|h_{tu}-H_u(v^t)|\le10^{-3}$ for all $t,u$ except with probability at most $R\,2^{-L/16}\le1/80$.
Moreover
\[
 \E\left[\frac1R\sum_{t=1}^R(B_t-F_{p_t}(v^t))_+\right]\le10^{-4}b .
\]
By Markov's inequality this average is at most $b/500$ except with probability at most $1/20$.
Both conclusions therefore hold with probability at least $15/16$.
On this event $\PER\le B=\min_t B_t\le2$ and
\begin{equation}\label{eq_average_payoff}
 \frac1R\sum_{t=1}^R F_{p_t}(v^t)\ge B-b/500 .
\end{equation}

We recall the multiplicative weights argument~\cite{ahk} for comparison with a set of indices.
The logarithm of the total weight increases by at most $-\gamma\sum_u p_{tu}h_{tu}$ per round.
The log weight of $u$ increases by at least $-\gamma h_{tu}-32\gamma^2$.
For any nonempty $U\subseteq\mathcal I$, lower bound the final total weight by the weight on $U$ and apply Jensen's inequality for $\log$ with probabilities $p_{1u}/p_1(U)$ on $U$.
Using the errors in $h_{tu}$ yields
\begin{equation}\label{eq_regret}
 \frac1R\sum_t\sum_u p_{tu}H_u(v^t)
 \le\frac1R\sum_t\sum_{u\in U}\frac{p_{1u}}{p_1(U)}H_u(v^t)
 +\frac{\log(1/p_1(U))}{\gamma R}+32\gamma+\frac2{1000}.
\end{equation}
Choose $\gamma,C_R$ so that the last three terms sum to at most $5/1000$ whenever $p_1(U)\ge2^{-16}s^2$.
This is possible since $\log(2/s)=O(H)$.
The inequality holds simultaneously for all such $U$.

Before rounding, the Gram entries and squared row norms of the concatenation are the averages over the rounds.
Changing each row by less than $b/10^5$ changes each Gram entry by at most $2b/10^5$.
Hence for every distribution $p$ the value of $F_p$ changes by at most $(1+2\kappa+6b)b/10^5\le 2b/10^5$.
Combining~\eqref{eq_regret} with~\eqref{eq_average_payoff} gives, for every such $U$,
\[
 J(v)+b\sum_{u\in U}\frac{p_{1u}}{p_1(U)}H_u(v)\ge B-b/100 .
\]
Use $U=\{0\}$ for the first objective bound in~\eqref{eq_game}.
If $\alpha(\mathcal B(v))>2^{-14}s^2$, we may take $U=\mathcal B(v)$.
The average of $H_u(v)$ there is less than $-1/20$, which proves the implication.
\end{proof}

\section{Obtaining the cut and counting the work}\label{sec_cut_proof}

\subsection{Generating several rounding trials}\label{sec_trials}

An independent draw in the full dimension requires a new matrix-vector product for every rounding trial.
We can reduce this cost by using correlated Gaussian draws.
The following observation applies to any success event in Gaussian space.

\begin{lemma}\label{lem_many}
Let $U$ be an $n\times q$ matrix with row norms at most one and let a procedure use $Ug$, $g\sim N(0,I_q)$, and $O(n)$ additional independent standard Gaussian coordinates.
Suppose it succeeds with probability at least $p_0>0$.
With probability at least $1-\nu$ one can obtain a success using $O(p_0^{-1}\log(2/\nu))$ trials.
Generating the inputs to all trials takes
\[
 O\left(n(q+p_0^{-1})\log^2(2/p_0)\log(2/\nu)\right)
\]
arithmetic operations and at most this many Gaussian draws and random signs.
The success event need not be known.
\end{lemma}

\begin{proof}
For one group of trials, draw $r=4\lceil\log_2(4/p_0)\rceil^2$ independent Gaussian vectors in the joint input space.
Compute the indicated products once for each.
For each of $N=\lceil1/p_0\rceil$ trials take a fresh independent uniform sign vector in $\{-1,1\}^r$ divided by $\sqrt r$.
Use its linear combination of the $r$ Gaussian vectors.
Compute the corresponding inputs by the same combination of the stored products.

Condition on the coefficient vectors.
Each resulting Gaussian vector has the standard law, and the cross covariance of any two is $\rho I$, where $\rho$ is the inner product of their coefficient vectors.
If the success event has Gaussian measure $p\ge p_0$, the probability of joint success is at most $p^{2/(1+|\rho|)}$ by the Gaussian H\"older inequality~\cite[Theorem 1(i)]{cdp}, since the joint covariance is bounded above by $(1+|\rho|)I$.
Average this bound over the coefficient vectors.
Since $\rho$ is the average of $r$ independent uniform signs, $\E e^{t\rho}\le e^{t^2/(2r)}$.
Thus
\[
 \E p^{2/(1+|\rho|)}
 \le p^2\E e^{2|\rho|\log(1/p)}
 \le 2p^2 e^{2\log^2(1/p)/r}\le4p^2 .
\]
The number of successes has mean $Np$ and second moment at most $Np+4N^2p^2$.
Cauchy-Schwarz gives a positive absolute probability of at least one success.
Independent repetitions prove the lemma.
\end{proof}

For a rounding procedure with expected weight $\mu$ and tolerance $r\in(0,1)$, a single trial attains weight at least $\mu-r$ with probability at least $r$ since the weight lies in $[0,1]$.
Indeed, for $\mu>r$ the weight is at most $\mu-r$ plus the indicator of success, and for $\mu\le r$ success is certain.
Lemma~\ref{lem_many} with $p_0=r$ and $\nu=1/16$ bounds the failure probability by $1/16$.
Appendix~\ref{sec_finite} allows another $1/16$ for numerical errors.
This proves the $7/8$ guarantee used in Section~\ref{sec_plan}.

\subsection{Work outside the oracle and solver calls}

\begin{lemma}\label{lem_other_work}
For any oracle as in Section~\ref{sec_mw_oracle}, Algorithm~\ref{alg_game} uses $O(mk L^3)$ word operations outside its oracle calls, where $k=K(b)$.
With $k=K(\xi)$ the work outside the single signed SDP call in the first case of Corollary~\ref{cor_normalized} is also $O(mk L^3)$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem_s} gives $\bar s$ in $O(mL)$ operations.
The test $\bar s\le\xi H^{3/2}$ in Corollary~\ref{cor_normalized} can be performed by squaring both sides.

\paragraph{Multiplicative weights.}
Only Algorithm~\ref{alg_game} needs the triples in~\eqref{eq_triples}.
For each vertex, list the neighbors with $P_{ij}\ge\bar s/8$ and pair them with its other neighbors.
The list and initial weights can be formed in $O((m/s)L)$ operations by comparing each $\alpha_u$ with powers of two.
The weight updates and normalizations are exact with $O(L)$ bits per entry, as shown in Lemma~\ref{lem_game}.
They cost $O(m/s)$ per round.
Thus the work of forming and updating the weights over $O(H)$ rounds is $O((m/s)(L+H))$.

\paragraph{Rounding.}
In Algorithm~\ref{alg_game} we concatenate $O(H)$ vectors of dimension $O(L/s)$ at each vertex.
The resulting dimension is $q=O(HL/s)=O(kL)$.
For a single solver call, Theorem~\ref{thm_signed} gives $q=O(kL/\ell_k)$.
Compute all edge inner products once in $O(mq)$ word operations.
In Lemma~\ref{lem_many} we use $p_0=b/128$ or $p_0=\xi/16$, respectively, so $1/p_0=O(k)$ in either case and $O(L^2)$ initial Gaussian vectors suffice.
Per trial the sums in~\eqref{eq_fshift}, all other scalar evaluations and the cut weight cost $O(mL)$ operations by Appendix~\ref{sec_finite}.
In all we use
\begin{equation}\label{eq_round_work}
 O\big((n+q)L^3+n(q+k)L^2+mq+mkL\big)=O(mkL^3)
\end{equation}
operations, since $n\le2m$ and $L=O(m)$.
The first term includes the bits and arithmetic for generating the initial Gaussians.
The second term allows for computing and combining the projections.
All loops have deterministic upper bounds.
\end{proof}

\subsection{General input weights and confidence}

\begin{proof}[Proof of Theorem~\ref{thm_reduction}]
Omit loops and let $W$ be the remaining total weight.
If $W=0$ return the empty cut and $B=0$.
Otherwise let $c_{\max}$ be the largest remaining weight.
Fix an absolute dyadic $c_*>0$ sufficiently small and let $\xi$ be the largest power of two at most $\max\{\eps/16,c_*/m^2\}$.
Define
\begin{equation}\label{eq_input}
 \lambda_{\rm in}=\frac{\xi c_{\max}}{100m}.
\end{equation}
Round the weights down to multiples of $\lambda_{\rm in}$ and remove zero weights and isolated vertices.
Combine parallel edges and normalize the remaining total $W'$ to one.
The sum of the integer weights in units of $\lambda_{\rm in}$ is at most $100m^2/\xi$.
The rounded integers have $O(\log(2m))$ bits.
We use the original word size to compare the input weights, to form these integers and to restore the original units.
We compute $W'$ as $\lambda_{\rm in}$ times the sum of the rounded integers.
The total $W$ is needed only in the proof.
All these operations, including sorting the edge list, fit in $O(mL)$ work.
We use the original $m$ as an upper bound.

Apply Corollary~\ref{cor_normalized} independently an odd number $O(\log(2/\delta))$ of times on the common rounded graph.
Take the heaviest cut on that graph and the median $B_{\rm med}$ of the bounds.
Compute the median by linear-time selection~\cite{select}, so the work for this step is linear in the number of runs.
With probability at least $1-\delta$ more than half of the runs succeed by the binomial tail bound.
Then $B_{\rm med}$ lies between the smallest and largest bounds of successful runs.
It is a valid upper bound on the normalized perimeter SDP, and the heaviest cut satisfies~\eqref{eq_normalized} with $B=B_{\rm med}$.

Extend the cut to the original graph by a common default sign on removed vertices.
Return the upper bound
\[
 B=W' B_{\rm med}+m\lambda_{\rm in}.
\]
Restricting any feasible vectors of the original perimeter SDP to the retained vertices preserves all remaining constraints.
The discarded terms have value at most $m\lambda_{\rm in}$, which proves $B\ge\PER$ in original units.
The cut has original weight at least $W'$ times its normalized rounded weight.

It remains to account for the lower bound imposed on $\xi$.
Lemma~\ref{lem_s} implies that $s/\log_2^{3/2}(2/s)\gtrsim 1/m^2$ on the rounded graph.
If $c_*/m^2$ determines the tolerance, choose $c_*$ small enough that the positive term in~\eqref{eq_normalized} is at least $2\xi$.
The surplus $\xi W' B_{\rm med}$ then covers $m\lambda_{\rm in}\le\xi W/100$ since $W'\ge(1-\xi/100)W$ and $B_{\rm med}\ge1/2$.
Otherwise $\xi\le\eps/16$ and the slack in~\eqref{eq_cut} covers both errors by the same inequalities.

All runs use the same normalized graph, the same deterministic approximation $\bar s$ and hence the same $K_f=k$.
By Corollary~\ref{cor_normalized}, $k=O(1/\xi)=O(1/\eps)$ and each run makes $O(\ell_k)=O(\log(2/\eps))$ calls.
This proves the bound on $Q$ in~\eqref{eq_calls}.
Summing~\eqref{eq_normalized_calls} over the $O(\log(2/\delta))$ runs proves the other bound in~\eqref{eq_calls}.
The work outside the calls is $O(mL)$ for the input reduction and $O(mk L^3)$ per run, as required.
\end{proof}

\subsection{The cost for fixed accuracy}\label{sec_fixed}

For small $K$ we can avoid linear systems altogether by changing only the evaluation of the exponential in Algorithm~\ref{alg_step}.
This gives a second bound for the same price and rounding procedures.

\begin{corollary}\label{cor_fixed}
The guarantee of the \hyperref[thm_cut]{main theorem} can be achieved in
\begin{equation}\label{eq_fixed}
 O\!\left(\frac{m}{\eps}\log^2(2m)
      \min\{\eps^{-1/2},\log(2m)\}\log(2/\delta)\right)
\end{equation}
word operations.
In particular, for fixed $\eps$ the dependence on $m$ is $O_\eps(m\log^2(2m))$ at constant confidence.
\end{corollary}

\begin{proof}
Here we use the direct polynomial approximation for the exponential~\cite{osv,sachdeva-vishnoi,lee-padmanabhan}.
Choose an integer $P\asymp KL$ with $P\ge L$ and $0\preceq \bar A\preceq PI$ in~\eqref{eq_transform}.
The matrix $I-2\bar A/P$ has spectrum in $[-1,1]$.
For the Chebyshev expansion in this matrix the periodic function is
$f(t)=\exp(-P(1-\cos t)/2)$.
On the strip $|\Im t|\le\sqrt{L/P}$ we have $|f(t)|\le e^{O(L)}$ since $\Re\cos t\le\cosh(\Im t)$.
Cauchy's estimate gives $\|f^{(L)}\|_\infty\le(C\sqrt{PL})^L$.
The interpolation and finite precision estimates of Lemma~\ref{lem_single} therefore give degree $O(L\sqrt K)$ after $O(KL^2)$ preparation.
The same recurrence now uses sparse matrix products in $O(m)$ operations each, with the entries computed to the needed precision once per price.
Thus the cost per exponential product is $O(mL\sqrt K)$, including $O(mL)$ for the entries.

For one signed call with $K_f=k$, multiplying by the step count and summing over the scales up to $K_{\max}\asymp k$ gives $O(mk^{3/2}L^2/\ell_k)$.
The preparation fits since $\ell_K=O(\sqrt K)$.
There are $O(\ell_k)$ calls.
In~\eqref{eq_round_work} the number of initial Gaussian vectors can be bounded by $O(\log^2(2k))=O(\sqrt k)$ in place of $O(L^2)$.
With $q=O(kL)$ the rounding work is then $O(mk^{3/2}L^2)$ as well.
Since $k=O(1/\xi)=O(1/\eps)$, using this evaluation when $1/\eps\le\lceil\log_2(2m)\rceil^2$ and the preceding one otherwise proves~\eqref{eq_fixed}.
\end{proof}

\section{Finite precision and failure probabilities}\label{sec_finite}

We give details for the word model of the \hyperref[thm_cut]{main theorem}.
After the input reduction, each run uses a constant number of $O(L)$-bit words per scalar.
All bounds below concern one run at constant confidence.
Choose the constant in $L\asymp\log(2m)$ so that $K_{\max}$, the operation count of one run and all reciprocals of positive normalized weights are at most $2^{L/100}$.
This is possible since the polynomial size bounds have fixed exponents and the operation count is polynomial in $L$.
The parameter $\delta$ is used only for the number of independent runs.
We count the cost of computing elementary functions and generating random inputs.

\subsection{Scalar operations}

Dyadic numbers with magnitude at most $2^{C L}$ and mesh $2^{-C'L}$, for fixed constants $C,C'$, take a constant number of words.
Fixed-point products, quotients to a prescribed mesh and comparisons take constant work, allowing longer intermediate products of a constant number of words.
Square roots can be computed by bisection in $O(L)$ operations.
When an argument may be zero, absolute input error $\Delta$ gives at most $\sqrt\Delta$ error in the square root after clipping the argument at zero.
We increase the constant in the precision for such computations.

For $\bar s$ in Section~\ref{sec_plan} and $h$ in~\eqref{eq_transform} we use the dyadic approximation in Lemma~\ref{lem_s}.
Degree sums, all tests for membership in~\eqref{eq_triples}, and the slot counts in Lemma~\ref{lem_table} use exact integer comparisons on the stored data.
For the slot counts only a constant relative approximation to each ideal probability is needed.
All entries with cancelling signed weights are identified by summing the signed integer weights first.
The positive quantities in Lemma~\ref{lem_table} are at least $2^{-O(L)}$ whenever they are nonzero, by the common denominators,~\eqref{eq_system} and the formulas for the probabilities.
This permits the required relative accuracy with $O(L)$ bits of absolute precision.

For any fixed $c>0$ the elementary function evaluations below can be done to absolute error $2^{-cL}$ in $O_c(L)$ word operations.
For logarithms scale the argument by a power of two into $[1,2]$ and use the series $2\sum_{j\ge0} t^{2j+1}/(2j+1)$ with $t=(x-1)/(x+1)$, including at $x=2$ for $\log 2$.
The tails decrease geometrically since $|t|\le1/3$.
For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ and the power series.
For sines and cosines on a bounded interval and for the exponential on $[-CL,CL]$, the Taylor polynomials of degree $O_{c,C}(L)$ suffice by the factorial remainder.
For a more negative exponent use zero, with $C$ chosen for the required error.
Compute successive terms recursively.
Each rounding error in the recurrence for the exponential is amplified by at most $\sum_{j\ge0}(CL)^j/j!=e^{CL}$ in the final sum.
The same bound with an adjusted constant covers trigonometric evaluations.
The Gaussian distribution function is evaluated by integrating the Taylor polynomial for $e^{-t^2/2}$ on $[-C\sqrt L,C\sqrt L]$.
Outside this interval use the Gaussian tail bound.
The absolute sum and the error amplification in the integrated series are $2^{O(L)}$, so increasing the constant in the mesh precision suffices.

\subsection{Stability of the shifted solves}

\begin{lemma}\label{lem_stability}
For the inverse product of Lemma~\ref{lem_shift}, all intermediate values and total amplification of additive roundoff errors are bounded by $2^{O(L)}$ except with probability at most $2^{-cL}$, for any prescribed fixed $c>0$.
The hidden constant may depend on $c$.
\end{lemma}

\begin{proof}
Fix the actual array probabilities from Lemma~\ref{lem_table} and consider exact matrix entries and the actual sampled indices.
Write $P_k=I-\gamma\widehat B_k$ in a single correction.
The conditional estimate in the proof of Lemma~\ref{lem_shift} with $y=0$ gives
$\E_k\|P_k x\|_{B^{-1}}^2\le\|x\|_{B^{-1}}^2$ for every fixed $x$.
For any fixed interval of inner iterations, the expected squared Frobenius norm of the product of its $P_k$ in Euclidean coordinates is at most $C n/h$.
Indeed apply the estimate successively to each coordinate vector and use Lemma~\ref{lem_system}.
One may generate the full sequence of $N_2$ samples in the analysis before using the independent random $j$.

A complete exact correction is a linear map $S$ of the residual.
The error map of the outer iteration is $I-SB$.
For any fixed interval of outer iterations the expected squared Frobenius norm of the product of these maps is at most $n$, by the Euclidean contraction in Lemma~\ref{lem_shift} and independence.
There are only $2^{O(L)}$ intervals of either kind.
Markov's inequality and a union bound give simultaneous operator norm bounds $2^{O(L)}$ except with the stated probability.

In the inner recurrence $v_{k+1}=P_kv_k+\gamma z$, an error in the residual is multiplied by a sum of at most $N_2$ such products, and an error in one update by a single product.
The representation $d=v_k-k\gamma z$ adds coefficients of size at most $O(N_2)$.
Errors at the end of one correction propagate through an interval of outer error maps.
It follows by summing these contributions that any prescribed sequence of local additive errors of norm at most $\Delta$ changes every intermediate vector by at most $2^{O(L)}\Delta$.
This also bounds the exact intermediate vectors by $2^{O(L)}$ for the allowed inputs.
Within one sparse product the entry multipliers have size at most $2^{O(L)}$ since a positive slot probability is at least the reciprocal of the array size.
The same bounds therefore hold for the partial sums in these products.

To account for using approximate entries, first set a magnitude limit twice the bound just obtained for the exact computation.
Up to the first violation of this limit, each product error from rounded entries is an additive perturbation bounded by $2^{O(L)}$ times the mesh width.
Choose that width $2^{-C'L}$ sufficiently small that the preceding propagation bound gives total error below both one and the required tolerance.
By induction the limit is never violated on the retained event.
The algorithm aborts on overflow and uses a default output, so its work bound also holds outside this event.
Taking the constants in the iteration count and the precision large enough divides the allowed failure probability between approximation error and this stability estimate.
\end{proof}

\subsection{Rounding the price updates}\label{sec_update_precision}

\begin{lemma}\label{lem_finite_price}
Algorithm~\ref{alg_step} admits a word implementation satisfying Lemma~\ref{lem_contraction}.
\end{lemma}

\begin{proof}
Stop the analysis at $\sigma$ as in Appendix~\ref{sec_block_proof}.
Before stopping,~\eqref{eq_spectrum} holds for each predicted price and the exact product on a sign vector has norm at most $\sqrt n e^L$.
Take a dyadic mesh $\Delta=2^{-C'L}$ for a sufficiently large absolute $C'$.
Use Theorem~\ref{thm_products} with precision and confidence high enough that the stored column $a_t$ is within $\Delta$ in Euclidean norm of the exact one, except with conditional probability at most $2^{-2L}$.
In the analysis only, replace any failed product before stopping by the ideal one rounded to this accuracy.
By a union bound the resulting process agrees with the actual one up to stopping except with probability at most $2^{-L/2}$.
Use a sufficiently fine dyadic mesh for the stored column to allow for rounding all its entries.

Compute $s_{ti}=a_{ti}^2/w_i$ for the stored column by exact rational arithmetic.
Use this value for the tests in~\eqref{eq_atten}, so $f_{ti}$ is dyadic.
Round $z_{ti}$ down to the mesh $\Delta$.
For the momentum first form $s_*=\max\{f_{ti}^2/w_i,\one_{\{\widetilde x_{ti}=\theta d_i\}}\}$ and then use
\begin{equation}\label{eq_round_momentum}
 p_i^\circ=\lceil\lambda p_{ti}+s_*-1\rceil_\Delta,\qquad
 \bar s_{ti}=1+p_i^\circ-\lambda p_{ti}.
\end{equation}
This changes $s_*$ by less than $\Delta$ upwards.
In particular $m_{ti}=w_i\bar s_{ti}\ge f_{ti}^2$ and~\eqref{eq_discrepancy} holds exactly for the stored updates.
The reset rule uses the actual $p_i^\circ$.
The powers of two in the parameters, the mesh for $p_i^\circ$ and the formula for $D_{t+1,i}$ imply that all price updates can be added exactly on a fixed finer dyadic mesh of $O(L)$ bits.
This includes the comparison with $\theta d_i$.
No denominator grows from iterating the update since $p_i^\circ$ is rounded at every step.

We detail the effect on the proof.
All price coordinates remain $O(\theta)$ by the deterministic increment bounds.
Since $w_i\ge2^{-O(L)}$, each stored $s_{ti}$ differs from its ideal value by at most $2^{O(L)}\Delta$.
The same additive error bound holds for its first three powers, for the clipped quadratic defining $z_{ti}$ and for the linear cancellation in~\eqref{eq_floor}.
For the lower bound on $\E_t z_{ti}$ in~\eqref{eq_scalar_bounds}, apply the exact moment argument to the ideal column and then use the bound on the clipped quadratic.
The tail estimate for the computed column follows directly from $s_{ti}\one_{\{s_{ti}>S_0\}}\le s_{ti}^3/S_0^2$ and the first and third moment estimates.
It requires no agreement of the two threshold tests.
The rounding in~\eqref{eq_round_momentum} perturbs the value of $\phi$ before the reset by at most $V\Delta$.
Lemma~\ref{lem_scale_change} is exact for the stored momentum.
Thus~\eqref{eq_drift} holds with an additional error at most $2^{O(L)}\Delta$.

Lemma~\ref{lem_taper} is deterministic for the computed column, and Lemma~\ref{lem_prefix} uses only the stored identities.
In Lemma~\ref{lem_quadratic}, changing the column in the first quadratic form and its squared norm costs at most $2^{O(L)}\Delta$ by the operator and vector bounds.
Away from $\widetilde x_{ti}=\theta d_i$, the additional mass in the bottom coordinate of~\eqref{eq_yfactor} is at most $w_i\Delta$, so it adds at most $O(\theta\Delta)$ per column after summing over vertices.
The trace equality in~\eqref{eq_average_trace} has the same additive error bound from the second moments.
All these errors total less than $2^{-L}$ by increasing $C'$.
They fit in the additive $O(L)$ terms of Appendix~\ref{sec_contraction}.

Finally take $\mathcal G_1$ to be the intersection of $\mathcal G_0$ in this analysis with agreement of the two processes.
Its complement has probability at most $2^{-L/4}$.
Restricting to this event can only decrease the two expectations in~\eqref{eq_block_dual} and~\eqref{eq_block_primal} since the errors on $\mathcal G_0$ are nonnegative.
Every product call has a deterministic iteration limit.
Even if the input price violates the spectral condition in~\eqref{eq_start}, the coordinate bounds alone suffice for the bounds on the price increments.
We use the same operation limits on such inputs and return $(\theta+L)\one$ and zero rows on overflow.
In the absence of overflow~\eqref{eq_prepare} enforces the coordinate bounds, and the normalization and rounding of the rows enforce their norm bounds.
\end{proof}

\subsection{Output rows, Gaussian projections and signs}

For~\eqref{eq_vectors} all nonzero denominators are at least $2^{-O(L)}$ by the fixed meshes and the lower bound on $w_i$.
Compute one reciprocal per row to sufficiently high $O(L)$-bit precision.
Shrink the row by $1-2^{-2L}$ and use entrywise precision such that its Euclidean rounding error is below $2^{-2L-1}$.
The norm remains at most one, and the change in~\eqref{eq_signed} is below $2^{-L}$ by Cauchy-Schwarz and $\sum_e c_e=\sum_i\pi_i=1$.
For $q_1$ entries per row this takes $O(n(L+q_1))$ operations.
The exact norm of a stored row can also be checked by summing dyadic squares.
For the concatenation in Algorithm~\ref{alg_game}, compute $R^{-1/2}$ once and use the same operations to shrink and round the rows as in Appendix~\ref{sec_mw_analysis}.
For Algorithm~\ref{alg_scales}, put $y=(x-L\one)/(K_{\max} L)$.
The bound $Z w^\top y$ has an $O(L)$-bit numerator and denominator since the $Z w_i$ share a denominator and the prices lie on a common dyadic mesh.
Thus $B'$ has the representation required by Theorem~\ref{thm_signed}.
For any solver with this output guarantee, $B=WB'-\zeta$ in Appendix~\ref{sec_mw_impl} also has an $O(L)$-bit numerator and denominator.
We compare these bounds exactly.

To generate two standard Gaussian coordinates, couple two independent uniform variables $U,V$ on $(0,1)$ to the midpoints of the intervals given by their first $C'L$ binary digits.
Use the Box-Muller formulas~\cite{box} with radius $\sqrt{-2\log U}$ and angle $2\pi V$.
Exclude $U<2^{-10L}$ and $1-U<2^{-10L}$ in the analysis.
On the remaining interval the formula and its first derivatives are bounded by $2^{O(L)}$.
The scalar computations above and sufficiently large $C'$ therefore give error at most $2^{-cL}$ per coordinate for any fixed $c$, in $O_c(L)$ operations including the random bits.
The exceptional probabilities sum to less than $2^{-L}$ over all draws in a run.
The projections in Appendix~\ref{sec_mw_impl} and the signed combinations in Lemma~\ref{lem_many} involve $2^{O(L)}$ terms of bounded magnitude $2^{O(L)}$ and can use this accuracy.
For each call to the oracle the numerical error in every projected loss can thus be made less than $10^{-4}$ before clipping and rounding, except with probability at most $2^{-L/4}$, conditionally on the input rows.

Compute the edge inner products of the stored dyadic vectors exactly to decide membership in~\eqref{eq_edge_sets}.
The added orthogonal coordinates need only a square root and a Gaussian coordinate per vertex.
In~\eqref{eq_residuals}, $\sqrt{1-\rho_{ij}^2}\ge\sqrt7/4$.
Every vertex average in~\eqref{eq_fshift} uses rational weights of word size.
The preceding scalar bounds therefore allow all final sign arguments to be computed to absolute error below $2^{-10L}$, with $O(L)$ work per edge and per vertex.
The intermediate signs in the definition of $\psi_i$ are not computed.

The ideal unshifted sign arguments are standard normal.
In the shifted rounding $X_i+\lambda f_i$ conditionally on $f_i$ is a translate of a standard normal since $X_i$ is independent of $f_i$.
Thus the chance of lying within $2^{-10L}$ of zero is at most $2^{-9L}$ in each case.
A union bound over all signs applies also to the dependent trials of Lemma~\ref{lem_many}.
These estimates are conditional on the actual stored rows used in each procedure.
Thus the probability of a numerical error changing a cut is below $1/16$, as used in Section~\ref{sec_plan}.
The algorithm compares cut weights on the rounded graph exactly as integers.

\end{document}